\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,fancyhdr}
\usepackage[margin=27mm,top=25mm,bottom=25mm,headheight=15pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{accent}{HTML}{115764}
\usepackage[unicode,colorlinks=true,citecolor=accent,linkcolor=accent,urlcolor=accent,
  pdfauthor={Chung Pang Mok and Huimin Zheng},pdftitle={Fermat's equation of exponent p over Q(zeta p)},
  pdfsubject={Heights, local criteria and simultaneous Frobenius descent}]{hyperref}
\title{Fermat's equation of exponent $p$ over $\mathbb{Q}(\zeta_p)$\\[5pt]
\large Heights, auxiliary primes and descent}
\author{Chung Pang Mok \and Huimin Zheng}
\date{15 December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\@title\par}
    \vspace{9pt}
    {\large\def\and{\quad and\quad}\@author\par}
    \vspace{5pt}
    {\small\@date\par}
  \end{center}}
\makeatother
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\K}{K_p}
\newcommand{\fP}{\mathfrak p}
\DeclareMathOperator{\Rad}{rad}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\num}{num}
\newcommand{\eqfer}{x^p+y^p=z^p}
\newcommand{\cutoff}{100\,000}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{criterion}[theorem]{Criterion}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\online}[2]{\href{#1}{#2}}
\setlist{itemsep=3pt,topsep=4pt,leftmargin=2em}
\newcommand{\la}{\lambda}
\newcommand{\vp}{v_\lambda}
\newcommand{\mP}{\mathfrak p}
\newcommand{\U}{\mathcal U}
\DeclareMathOperator{\Cl}{Cl}

\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\Sig}{\mathcal S}
\newcommand{\CC}{\mathcal C}
\newcommand{\W}{\mathcal W}

\newcommand{\cA}{\mathcal A}
\newcommand{\cP}{\mathcal P}
\newcommand{\V}{\mathcal V}

\newcommand{\ph}{\varphi}
\newcommand{\tri}{\mathcal T}
\DeclareMathOperator{\Span}{span}
\newcommand{\D}{\mathcal D}
\newcommand{\C}{\mathcal J}

\newcommand{\fq}{\mathfrak q}

\newcommand{\Threshold}{\mathfrak b}
\numberwithin{equation}{section}
\begin{document}
\maketitle
\begin{abstract}
We study $x^p+y^p=z^p$ over the field generated by a primitive $p$th
root of unity. For the second case we give a criterion based on
Frobenius evaluations at several rational primes. We apply moment
tests to successive kernels of these evaluations. For a support of
size $s\ge2$, a determinant for polynomials odd about varying
centres shows that $s^2$ nonzero even coefficients suffice for
vanishing in the Kolyvagin--Sweeney system. It also bounds the span of the
Kummer classes arising at a step of descent. Short integral relations
yield a separate criterion that allows interior points on the residue
curve. Using published class group computations and additional finite
checks, we exclude nontrivial points for odd primes $p<163\,577\,356$.
With the Dedekind zeta zero hypothesis the bound becomes $2^{31}$.
Separately, a uniform number field $abc$ inequality gives an asymptotic
result for conductors of polynomial size. We give no numerical starting
point for the asymptotic result.
\end{abstract}

\section{Introduction}\label{intro}
For an integer $m\ge1$, let $\zeta_m$ be a primitive $m$th root of unity and set $K_m=\Q(\zeta_m)$. For an odd prime $p$, write $F_p$ for the projective curve $\eqfer$. We call a point \emph{trivial} if one of its coordinates vanishes. Since the equation is homogeneous and $\mathcal O_{K_m}=\Z[\zeta_m]$, a nontrivial point over $K_m$ exists if and only if there is a solution in nonzero elements of $\Z[\zeta_m]$.

We distinguish two questions. How fast can the field grow with $p$
while a height argument still applies? At a given exponent, which
local computations supply enough information for a descent?
The answers have different inputs and leave a possible finite gap.

\begin{theorem}[Changing conductor]\label{a-th:large}
Assume the uniform height inequality \eqref{a-eq:abc}. For every
$A>0$, for all sufficiently large primes $p$ and all
$1\le m\le p^{A}$, the curve $F_p$ has a nontrivial point over
$K_m$ if and only if $3\mid m$. In particular all points over $K_p$
are trivial for sufficiently large $p$.
\end{theorem}

\begin{theorem}[Finite ranges]\label{range}
For every odd prime $p<163\,577\,356$, the curve $F_p$ has only
trivial points over $K_p$. With GRH for Dedekind zeta functions the
same conclusion holds for every odd prime $p<2^{31}$.
\end{theorem}

The first interval uses published computations of Buhler--Harvey and
Hart--Harvey--Ong \cite{BH,HHO} and the checks in Section~\ref{d-sec:range}.
It uses neither $abc$ nor a zero hypothesis. For the second interval
we prove the existence of one suitable rational prime, using its full
orbit in the cyclotomic field. We need no information on the sizes of
the detecting primes used in \cite{HHO}.

\subsection{The descent problem}
Write $K=K_p$, $\zeta=\zeta_p$ and $\la=1-\zeta$, with $\vp(\la)=1$.
Scale the minimum $\la$-adic order to zero. In Case~I all three orders
are zero. In Case~II one is positive, and after permuting signed
coordinates we can write $u^p+v^p=1$ with $\vp(v)>0$. For $p\ge5$ put
\[
 I=\{i\in\{2,4,\ldots,p-3\}:p\mid\num(B_i)\},\quad
 \iota=|I|,\quad r=\dim_{\F_p}\Cl(K)/p\Cl(K).
\]
Here $B_i$ are defined by $T/(e^T-1)=\sum_i B_iT^i/i!$.
Vandiver at $p$ means that $p$ does not divide the class number of
the maximal real subfield.

\begin{theorem}[A rank criterion]\label{rankmain}
Assume Dedekind GRH and $p\ge10^8$. If Vandiver holds at $p$ and
\[
 \iota(\iota+1)<(p-3)/2 ,
\]
then $F_p(K)$ has only trivial points. More generally in Case~II,
the criterion $r^2<h$ (or $r^2=h$ and $r>1$) suffices if the odd support passes
\eqref{s-test} at $X_0$. Here $h$ is the dimension of the space of
cyclotomic unit classes in \eqref{units} and $h\ge(p-3)/2-\iota$.
\end{theorem}

Under the hypotheses on primes and reductions in Theorem~\ref{f-th:pool},
a normalized step of descent
has $p-1$ quotients $U_j$ in \eqref{quotients}. A nonzero span of
their classes must have dimension $d$ satisfying $h\le d^2$. In fact
the inequality is strict for $d>1$. Once the initial reduction holds throughout $\cP(Y)$,
one orbit at $q\in\cP(Y)$ of rank $s_q$ with $b_q>s_q^2$ and $(r-s_q)^2<h$ already
suffices. Here $b_q$ counts nonzero even coefficients at $q$. The
orbit need not generate the full class group modulo $p$.

\subsection{Relation to earlier work}
Kummer and Hilbert treated the regular case. Kolyvagin developed
criteria for the first and second cases over cyclotomic fields and
their towers \cite{K95,K99,K01}. In particular,
\cite[Theorems 4 and 6]{K99} already excludes Case~I for
$p\le7568\cdot10^{14}$ or $\iota\le\lfloor\sqrt p\rfloor-2$.
We include an elementary logarithmic derivative argument for the
bounds used here. Our main concern is Case~II. The classical use of a single
small detecting prime in the rational problem is also relevant.
For example, the top-level second-case criterion formalized in
\cite{Tay} takes $x,y,z\in\Z$. For coordinates in $K$ one must
account for different reductions at the primes above a split $q$.

Sweeney \cite[Theorem 2 and Proposition 2.1.1]{Sw} isolated a system
of coefficient equations from Kolyvagin's descent. His sufficient
size bound grows exponentially in the character count. We give a
quadratic bound for the whole system, an exact two-character
threshold and a finite refinement through dimension eleven.
Sweeney's Proposition~2.2.1 already gives a triangular bound for
the vanishing of the first function $\ph$ alone. The coefficient equations can
also be used after a separate test has removed the interior reductions.
This allows several primes to be used in sequence.

The asymptotic strategy has a direct precedent. In their joint
Appendix~A to \cite[pp.~67--75]{Sw}, Kolyvagin and Sweeney combine a
uniform $abc$ conjecture with an abelian height bound. Their
Corollary~A.10 includes the diagonal $m=p$ and, under their hypothesis,
a longer range in the tower of $p$-power conductors. Our argument
uses the different field dependence in \eqref{a-eq:abc}. A factor
$d^u$ is harmless for polynomial conductor growth with a suitable
fixed $u>0$. This observation does not recover their entire tower
range.

\lead{External inputs}
We state the height and zeta hypotheses at the places where they are
used. The precise statements from the December 2026 release and the
independent checks are recorded in \cite{OAI,MIT,ERH}. These checks
concern the external inputs. The arguments and computations in this
paper have not been formally verified.

\lead{Organization}
Sections~\ref{a-sec:height}--\ref{prelim} give the height argument and
the local algebra. Sections~\ref{coeff}--\ref{pooled} prove the
determinant and the combined rank bound. Sections~\ref{orbits}--\ref{d-sec:range}
give the selection theorem, the successive reductions and the finite
verification. The appendices give sharper local tests, computations and
limitations of the method.

\clearpage
\begingroup
\small
\tableofcontents
\endgroup

\subsection*{How the results fit together}
\noindent
The three main conclusions have separate proofs. The height calculation
does not enter the finite bounds. The following guide indicates what
must be checked for each conclusion.

\begin{center}
\small
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}p{.24\linewidth}p{.42\linewidth}p{.275\linewidth}@{}}
\toprule
Question & Argument & External input\\
\midrule
Varying conductor & Lemmas~\ref{a-lem:upper} and \ref{a-lem:lower},
then Theorem~\ref{a-th:large} & Uniform inequality \eqref{a-eq:abc}\\
Case~II at small rank & First reduction, simultaneous evaluations,
Theorem~\ref{f-th:pool} and Lemma~\ref{d-lem:family} & Dedekind GRH and
the rank tests of Theorem~\ref{rankmain}\\
$p<163\,577\,356$ & Short relations and the final fifteen rows in
Theorem~\ref{d-th:range} & Class group data and the least-prime
test of \cite{BH,HHO}\\
$10^8\le p<2^{31}$ & One orbit by Corollary~\ref{s-simple},
then Theorem~\ref{direct} & Dedekind GRH and \cite{HHO}\\
$p\le125\,000$ & Independent certificates in Appendix~\ref{cert}
& The classical criteria of \cite{K95,K99}\\
\bottomrule
\end{tabular}
\end{center}

\noindent
For a proposed list of primes, Theorem~\ref{direct} states the direct
test. Theorem~\ref{s-successive} allows the list for the initial point
to differ from the list for subsequent steps. Proposition~\ref{s-rankone}
supplies orbits of rank one without the initial condition. Proposition~\ref{s-cover}
explains the difficulty in imposing that condition by density alone.
\clearpage

\section{Heights over varying number fields}\label{a-sec:height}
Let $K$ have degree $d$ and absolute discriminant $|D_K|$. For a place $v$ over a place $w$ of $\Q$, take the absolute value extending the usual one at $w$ and put $n_v=[K_v:\Q_w]/d$. For $P=(x_1:x_2:x_3)$ with all $x_i\ne0$, set
\[
 h(P)=\sum_v n_v\log\max_i|x_i|_v,\qquad
 \Rad_K(P)=\frac1d\sum_{\substack{\fP\text{ finite}\\
 \ord_{\fP}(x_i)\text{ not all equal}}}\log N\fP .
\]
Write $h(t)=h(t:1)$ for the analogous two-coordinate height. All logarithms are natural. Both quantities above are invariant under common scaling.

\subhead{The uniform input}
For each fixed $u>0$ there is a constant $C_u>0$, independent of $K$, such that for $B=(b_1:b_2:b_3)$ with $b_1+b_2+b_3=0$ and $b_1b_2b_3\ne0$,
\begin{equation}\label{a-eq:abc}
 h(B)\le 2\Rad_K(B)+C_u d^u\left(1+\frac{\log |D_K|}{d}\right).
\end{equation}
Indeed, in \texttt{sharp\_higher\_abc} of \cite{OAI} take $n=2$, $\varepsilon=1$, $b=1$, and $F=E=K$. The exceptional polynomial is $1$. The coordinate ratios generate a field of relative degree one over $F$, and the relative ramification term vanishes. In particular, the same $C_u$ works for the entire family of fields. The verification report \cite{MIT} covers this Lean statement. The deductions and the computations here have not been formalized in Lean.

\begin{lemma}\label{a-lem:upper}
Every nontrivial $P\in F_p(K)$ satisfies
\begin{equation}\label{a-eq:upper}
 (p-6)h(P)\le C_u d^u\left(1+\frac{\log |D_K|}{d}\right).
\end{equation}
\end{lemma}
\begin{proof}
Put $M_v=\max_i|x_i|_v$. By the product formula,
\[
 \sum_v n_v\sum_{i=1}^3\log\frac{M_v}{|x_i|_v}=3h(P).
\]
All terms are nonnegative. At a prime $\fP$ counted by the radical, some coordinate has order at least one above the minimum, contributing at least $(\log N\fP)/d$. Hence $\Rad_K(P)\le3h(P)$. For $P=(x:y:z)$, the triple $B=(x^p:y^p:-z^p)$ has height $p h(P)$ and the same radical as $P$. Apply \eqref{a-eq:abc}.
\end{proof}

\begin{lemma}\label{a-lem:lower}
If $3\nmid m$ and $P\in F_p(K_m)$ is nontrivial, then
\[
 h(P)\ge c_0,\qquad c_0=\tfrac14\log(3/2).
\]
\end{lemma}
\begin{proof}
Write $P=(a:b:1)$. The prime $3$ is unramified in $K_m$, and the same automorphism $\sigma(\zeta_m)=\zeta_m^3$ induces Frobenius at every place above $3$. If $\sigma(a)=a^3$ and $\sigma(b)=b^3$, applying $\sigma$ to $a^p+b^p=1$ gives
\[
 1=a^{3p}+b^{3p}=(a^p+b^p)^3-3(ab)^p(a^p+b^p)=1-3(ab)^p,
\]
which contradicts $ab\ne0$. Choose $t\in\{a,b\}$ with $\Delta=t^3-\sigma(t)\ne0$.

\noindent
At $v\mid3$ one has
\[
 |\Delta|_v\le \tfrac13\max(1,|t|_v)^3\max(1,|\sigma(t)|_v).
\]
For $|t|_v\le1$ this is the Frobenius congruence, since $3$ is a local uniformizer. For $|t|_v>1$, apply the congruence to $t^{-1}$ and use
$t^{-3}-\sigma(t)^{-1}=-\Delta/(t^3\sigma(t))$.
At the other finite places replace $1/3$ by $1$, and at the infinite places replace it by $2$. The weights over $3$ sum to one, as do the archimedean weights. The product formula gives
\[
 0\le3h(t)+h(\sigma(t))+\log 2-\log 3
   =4h(t)-\log(3/2).
\]
Now $h(P)\ge h(t)$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{a-th:large}]
Suppose $3\nmid m$. Take $u=1/(2A)$ in \eqref{a-eq:upper}. The cyclotomic discriminant formula gives $d=\varphi(m)\le m$ and $|D_{K_m}|^{1/d}\le m$. Thus $(p-6)c_0\le C_u\sqrt{p}(1+A\log p)$ for $p\ge7$, which fails uniformly for large $p$. If $3\mid m$, let $\omega\in K_m$ be a primitive cube root of unity. For every prime $p>3$, the point $(-\omega:-\omega^2:1)$ lies on $F_p$, since raising to $p$ permutes $\omega$ and $\omega^2$.
\end{proof}

\section{Kummer classes and the two cases}\label{prelim}

Let $p\ge5$ be prime, $K=\Q(\zeta)$ with $\zeta=\zeta_p$,
$\la=1-\zeta$, $G=\F_p^\times$ acting by $\sigma_a\zeta=\zeta^a$,
and $A=\Cl(K)/p\Cl(K)$. Write $\U\subset K^\times/K^{\times p}$
for the radical of the maximal everywhere unramified elementary abelian
$p$-extension of $K$. The Kummer pairing identifies $A$ with
$\operatorname{Hom}(\U,\mu_p)$. Put
\[
 r_i=\dim_{\F_p}\U^{(i)},\quad r=\sum_i r_i,\quad
 I_*=\{i:r_i>0\},\quad S=|I_*|,\quad S^-=\#\{i\in I_*:i\ \text{odd}\},
\]
where $(i)$ denotes the character $a\mapsto a^i$ modulo $p-1$.
Since $A^{(0)}=0$ by the ideal norm to $\Q$, $1\notin I_*$. Also
$S^-\le r^+=\dim A^+$. Vandiver at $p$ means $r^+=0$.
The Kummer pairing is equivariant for the action on $\mu_p$, so
component $i$ pairs with $1-i$. Extension and norm identify $A^+$
with the corresponding quotient for the real subfield since $2$
is invertible. We work with $p\ge5$ until the separate treatment of
$p=3$.

\[
 \Sig=\{[x]\in K^\times/K^{\times p}: v_\mP(x)\in p\Z
             \text{ for all finite }\mP\},
 \qquad \U=\{[x]:K(x^{1/p})/K\text{ is unramified}\}.
\]
We use additive notation on these spaces, with $\U\subseteq\Sig$.
The ideal map $(x)=\mathfrak a^p\mapsto[\mathfrak a]$ gives an exact sequence
\[
 0\longrightarrow \mathcal O_K^\times/\mathcal O_K^{\times p}
 \longrightarrow\Sig\longrightarrow\Cl(K)[p]\longrightarrow0 .
\]
The odd unit part consists of $\mu_p$ classes, since
$\epsilon/\bar\epsilon$ is a root of unity. By Herbrand's theorem
\cite[Theorem~2.2.3]{Sh}, odd class characters other than $1$ can
occur only at $1-i$ with $i\in I$. In particular $\Sig^{(p-2)}=0$
since $B_2=1/6$. Here and below $p\ge5$. The character support is
the same on class group $p$-torsion and modulo $p$, by decomposition
of the $p$-primary group using Teichm\"uller lifts.
Moreover $\Sig^{(0)}=0$, since the norm of a representative of a fixed
class is a rational $p$th power and represents $(p-1)$ times that class.
Consequently the even support of $\U$ is contained in $I$. Its odd
support is contained in $1-I$, by the exact sequence, Herbrand's
theorem and $1\notin I_*$. Thus $S\le2\iota$.

\subsection{The depth of an initial point}
\begin{lemma}\label{f-lem:depth}
Write a Case~II solution as $u^p+v^p=1$ with $n=\vp(v)>0$.
Then $n\ge p$, and the classes of $A_j=(1-v\zeta^j)/(1-v)$
belong to $\U$ for every $j\in\F_p$.
\end{lemma}
\begin{proof}
The $A_j$ lie in $\Sig$ as classes. At poles of $v$ the orders cancel,
and away from $\la$ at most one factor of $1-v^p=u^p$ can have
positive order. All factors are units at $\la$.

At $\la$ use $\mathcal O_{K,\la}/p=\F_p[T]/(T^{p-1})$, with
$\zeta=\exp T$. Divide a local unit by its residue constant and take
the truncated logarithm. This map is additive on multiplicative
classes, kills $p$th powers of units and is equivariant for
$\sigma_a T=aT$. For a class in $\Sig$ first divide out the required
power of $\la^p$. The resulting unit is unique modulo $p$th powers
of units. Consequently the coefficient of $T^{p-2}$ is zero on $\Sig$.

If $n\le p-3$, write $v=cT^n+\cdots$, $c\ne0$. In
\[
 \log A_j=-\sum_{m\ge1}v^m(\exp(mjT)-1)/m
\]
only terms with $mn\le p-2$ matter. The coefficient of $T^{p-2}$
has leading term $-cj^{p-2-n}/(p-2-n)!$ as a polynomial in $j$.
It cannot vanish on $\F_p$. Thus $n\ge p-2$.

If $n=p-2$, then $A_1=1+c'\la^{p-1}\bmod\la^p$ with $c'$ a unit.
All conjugates have the same leading term, so the norm has order
exactly $p-1$ after subtracting one. But this rational norm is a
$p$th power by valuation divisibility, and any such local unit reducing
to one is one modulo $\la^p$. This excludes $n=p-2$.

For $n\ge p-1$ one has $A_j\equiv1\bmod\la^p$. For such a unit $A$,
$((1+\la Y)^p-A)/\la^p$ is integral with separable reduction
$Y^p-Y+\overline{(1-A)/\la^p}$, using Wilson's theorem. Thus the
extension is unramified here, and elsewhere by valuation divisibility.
The principal prime $(\la)$ splits completely by class field theory.
For $n=p-1$ and $j=1$ the displayed constant is nonzero, precluding
a local root. This proves the lemma.
\end{proof}

\subsection{Descent by a quotient}
Let $\vp(\la)=1$. Consider the set $\mathcal A$ of $u\in K^\times$ with
$u^p\ne1$ such that, for all finite primes $\mP$,
\begin{equation}\label{d-eq:family}
 v_{\mP}(1-u^p)\in p\Z,\qquad \vp(1-u^p)=pn>0.
\end{equation}
A Case~II solution gives an element of $\mathcal A$ by permuting
signed coordinates and dividing by a unit at $\la$. The definition
does not require $1-u^p$ to be a global $p$th power.

One has $u\equiv1\bmod\la$. Exactly one of the $p$ factors
$1-u\zeta^j$ has order greater than one. Indeed, their quotients by
$\la$ have pairwise distinct residues in $\F_p$. Multiply $u$ by a
$p$th root of unity to make the exceptional factor $1-u$. Henceforth
take this normalization. Then
\begin{equation}\label{d-eq:depth}
 \vp(1-u)=p(n-1)+1\ge2,\qquad n\ge2.
\end{equation}
For $j\in G$ put
\begin{equation}\label{quotients}
 W_j=\frac{1-u\zeta^j}{1-\zeta^j},\qquad
 U_j=W_j/W_1,\qquad d(u)=\dim_{\F_p}\langle[U_j]:j\in G\rangle .
\end{equation}

\begin{lemma}\label{d-lem:family}
For $u\in\mathcal A$ normalized as above, $[U_j]\in\U$ for all
$j\in G$. If $U_j=z^p$ in $K$ for any $j\ne1$, then $z\in\mathcal A$
with integer $n-1$ in \eqref{d-eq:family}.
\end{lemma}
\begin{proof}
At any prime away from $\la$, poles of $u$ cancel in $U_j$.
Otherwise at most one factor of $1-u^p$ has positive valuation, a
multiple of $p$. Thus adjoining a $p$th root of $U_j$ is unramified
there, since locally one can remove a $p$th power to get a unit.
For $j\ne1$ one has
\begin{equation}\label{d-eq:single}
 1-U_j=\frac{(1-u)(\zeta-\zeta^j)}
 {(1-\zeta)(1-\zeta^j)W_1},\qquad \vp(1-U_j)=p(n-1).
\end{equation}
At $\la$ the monic polynomial $((1+\la Y)^p-U_j)/\la^p$ is integral
with separable reduction $Y^p-Y+\mathrm{const}$ because
$p/\la^{p-1}\equiv(p-1)!\equiv-1\bmod\la$. This gives the desired
unramified extension. The case $j=1$ is trivial.

Away from $\la$, the poles of $u$ cancel in $(1-u)/W_1$. Where $u$
is integral each order in that quotient is a multiple of $p$.
Thus \eqref{d-eq:single} gives the claimed descent, including $z^p\ne1$.
\end{proof}
In particular a descent may also preserve a list of conditions
$u^p\equiv1$ at primes away from $p$, provided one proves
$u\equiv1$ there for the normalized member. Both factors in $U_2$
then reduce to one. Multiplication of the next member by a $p$th
root of unity preserves its $p$th power.

\lead{A height consequence}
After multiplying $u$ by a $p$th root of unity as in \eqref{d-eq:depth},
$\vp(1-u)=p(n-1)+1$. Thus the absolute logarithmic projective
height of the initial point satisfies, by Lemma~\ref{f-lem:depth},
\begin{equation}\label{basic}
 h(x:y:z)\ge h(u)\ge \frac{p(n-1)+1}{p-1}\log p-\log 2
 \ge \left(p+\frac{1}{p-1}\right)\log p-\log 2 .
\end{equation}
Indeed the place $\la$ alone contributes the first log term to
$h((1-u)^{-1})\le h(u)+\log 2$. This bound uses no GRH or class
number assumption.
We give an additional estimate by pairing factors in Appendix~\ref{pair}.

\subsection{Case I}
The following argument uses the classical idea of comparing the
odd part of a Kummer group with logarithmic derivatives, as in the
Eichler and Mirimanoff criteria. We include details for coordinates
in $K$ and variable $\la$-adic units. See also \cite{K99,Gr}.

\begin{proposition}\label{d-prop:first}
If $(d_0+2)(d_0+3)<p-2$ for $d_0=\min(r,\iota)$, then Case~I is impossible.
\end{proposition}
\begin{proof}
Suppose $u^p+v^p=1$ with $u,v$ units at $\la$. Their residues sum to
one. Interchanging $u$ and $v$ if necessary, write
$w=\bar u\in\F_p\setminus\{0,1,-1\}$, possible since $p\ge5$.
For $a\in\F_p$ the elements
\[
 B_a=\frac{1-u\zeta^a}{1-u}
\]
are units at $\la$, and their valuations away from $\la$ are divisible
by $p$ by the same factorization as in Lemma~\ref{d-lem:family}.
Use the truncated logarithm of Lemma~\ref{f-lem:depth}.
The image of $\Sig$ in the odd part of its target has dimension at
most $r+1$ by the ideal map. It also has dimension at most $\iota+1$,
since the odd image is supported on $\{1\}\cup(1-I)$ and every
character occurs at most once in the target.
Write $c_j=[T^j]\log((1-w\exp T)/(1-w))$. In the logarithm of $B_a$
the coefficient of $T^j$ is a polynomial in $a$ of degree at most $j$
with leading coefficient at degree $j$ equal to $c_j$. Indeed expand
$\log(1-u(T)(\exp(aT)-1)/(1-u(T)))$ and retain terms of degree
$j$ in $a$. These use only the constant term $w$ of $u(T)$.
Polynomials of distinct degrees below $p$ are independent as functions
on $\F_p$. By matrix rank, at most $d_0+1$ odd $c_j$ are nonzero.

Put $m=d_0+2$. Consequently the following $m$ truncated series are
linearly dependent over $\F_p$.
\[
 \log H_b(\exp T),\qquad H_b(X)=\frac{1-wX^b}{1-wX^{-b}},
 \qquad 1\le b\le m .
\]
Indeed their only possible terms are $2c_j b^j T^j$ for odd $j$.
Differentiating, a nontrivial linear combination of $X H_b'/H_b$
vanishes to order at least $p-2$ at $X=1$. The common denominator
and numerator have degrees at most $\sum_{b\le m}2b=m(m+1)$.
As the denominator is a unit at $1$, this is an identity.

Take the largest $b$ used and put $h=\operatorname{ord}(w)>2$.
Choose $\xi$ of order $bh$ with $\xi^b=w$ in $\overline{\F}_p$.
Such a lift exists by surjectivity of
$(\Z/bh)^\times\to(\Z/h)^\times$ and $p\nmid bh$.
It gives a simple pole of $XH_b'/H_b$, and no smaller index can
have a pole there because $bh\nmid jh$ for $0<j<b$. This is a
contradiction.
\end{proof}

\section{Frobenius evaluations and the coefficient system}\label{coeff}
We always distinguish rational auxiliary primes $q$ from prime ideals
$\fq$ above them. In the local statements only $q\equiv1\bmod p$
is implicit. We state explicitly when $p\nmid k=(q-1)/p$ is used.

Let $q=kp+1$ be a rational prime. For $\fq\mid q$
write $t=\zeta\bmod\fq$, and use the stripped logarithm
\[
 t^{L_\fq(x)}=(q^{-v_\fq(x)}x\bmod\fq)^k .
\]
It is well defined on multiplicative classes. On $\U$ it describes
Frobenius. Let $s_q$ count the components on which $L_\fq$ is nonzero,
and $s_q^-$ count just the odd ones. These counts are independent of
$\fq\mid q$. The span of the evaluations above $q$ has dimension $s_q$,
since translating by $a$ multiplies component $i$ by $a^i$ in a common
logarithm base. Each nonzero component contributes one direction even
when $r_i>1$.
For fixed $t$ let $\fq_a$ denote the prime with $\zeta\mapsto t^a$,
and let $\ell$ denote the logarithm $t^{\ell(b)}=b^k$ on
$\F_q^\times$. Write $L_a=L_\fq\circ\sigma_a$ in the common base $t$.
Thus $L_a=aL_{\fq_a}$ and
\begin{equation}\label{d-eq:equiv}
 L_{ab}([x])=L_a(\sigma_b[x]).
\end{equation}
For a stable subspace $V\subseteq\U$ write $s(q,V)$ for the number
of its characters detected at $\fq$. It equals the dimension of the
span of the restrictions of all $L_a$ to $V$, by character independence.

\subsection{The unit coefficients}\label{unitsec}
For a fixed choice of $\fq$ write
\[
 \begin{gathered}
 \gamma_i=\gamma_i(\fq)=-\sum_{a=1}^{p-1}a^{-i}\ell(1-t^a)
 \quad(1\le i\le p-2),\\
 B_q=\{2\le i\le p-3:i\text{ even},\,\gamma_i\ne0\},\qquad b_q=|B_q|.
 \end{gathered}
\]
Let $L(h)=\ell(1-t^h)$ when $h\ne0$, $L(0)=-\ell(p)$.
As $\prod_{h\ne0}(1-t^h)=p$, the sum of $L$ on $\F_p$ is zero.
The interpolating polynomial on $\F_p$ therefore has zero coefficient
at degree $p-1$. Also $L(-h)=L(h)-kh$, so
\begin{equation}\label{c-eq:L}
 L(h)=L(0)+\tfrac k2 h+\sum_{i\in B_q}\gamma_i h^i .
\end{equation}
The coefficient at each positive degree $i\le p-2$ is obtained by
summing against $-h^{-i}$ on $\F_p^\times$. In particular $\gamma_1=k/2$
and all higher odd coefficients vanish.
For even $2\le i\le p-3$ let
\begin{equation}\label{units}
 C_i=\prod_{a=1}^{p-1}
 \left(\frac{1-\zeta^a}{1-\zeta}\right)^{-[a^{p-1-i}]_p},
 \qquad
 \CC=\langle[C_i]:i=2,4,\ldots,p-3\rangle,\quad h=\dim\CC ,
\end{equation}
where the brackets in the exponent denote the least nonnegative
residue. These are units and $L_{\mathfrak q}([C_i])=\gamma_i(\mathfrak q)$
by coefficient extraction from $L$. Each class has character $i$
by reindexing. Moreover
\begin{equation}\label{f-eq:h}
 h\ge(p-3)/2-\iota .
\end{equation}
Indeed the coefficient at degree $i$ in the normalized truncated
logarithm of $(1-\zeta^a)/(1-\zeta)$ is $B_i(a^i-1)/(i\,i!)$.
This follows by logarithmic differentiation of
$(\exp(aT)-1)/(a(\exp T-1))$ over $\Q$, then reduction at $p$.
The coefficient for $C_i$ is $B_i/(i\,i!)$, nonzero if $i\notin I$.
Nonzero classes of distinct characters are independent.
The notation $h$ without an argument means this dimension and $h(P)$
denotes height. In particular $b_q\le h$. In the base $t^a$ the
coefficient at $\fq_a$ is $a^{i-1}\gamma_i(\fq)$ for even $i$.

\begin{lemma}\label{irrunits}
If $i\in I$ then $[C_i]\in\U$. Under Vandiver one has
$r_i\le1$ for all $i$ and $r\le\iota$.
\end{lemma}
\begin{proof}
The only possible nonzero coefficient of the truncated logarithm of
$C_i$ has degree $i$ by equivariance. It vanishes by the calculation
above. Remove the Teichm\"uller lift of the constant residue, a local $p$th
power. The resulting unit is one modulo $\la^{p-1}$. Its image modulo
$\la^p$ has trivial Galois action since the action on
$\la^{p-1}/\la^p$ is trivial. This image is well defined on the local
unit class because a $p$th power reducing to one is one modulo
$\la^p$. The character $i$ is nontrivial, so the image vanishes.
Now use the separable reduction argument of Lemma~\ref{f-lem:depth}.
Under Vandiver, $\U$ is even and the even part of $\Cl(K)[p]$
vanishes. The exact sequence of Section~\ref{prelim} therefore
places $\U$ inside the even unit classes. Each nontrivial even character occurs there once.
Indeed Dirichlet's logarithmic embedding gives the augmentation
representation on complex places. The multiplicities carry over to
$\F_p$ by the integral Teichm\"uller idempotents on the free unit
lattice tensored with $\Z_p$. The even support is contained in $I$.
\end{proof}

\subsection{The row at an individual prime}\label{rows}
Fix a normalized member of \eqref{d-eq:family}. Suppose
$u^p\equiv1\bmod\fq$. Write
$E_{\fq}(X)=\sum_{i\in B_q}\gamma_i(\fq)X^i$.
Let $\tau\in\F_p$ satisfy $u\bmod\mathfrak q=t^{-\tau}$.
Interpolate $j\mapsto L_{\mathfrak q}([U_j])$ on $G$ in degrees
$\le p-2$ and discard the constant to obtain $P_{\mathfrak q}$.
If $\tau=0$, then $P_{\mathfrak q}=0$. Otherwise, modulo constants,
\begin{equation}\label{f-eq:row}
 P_{\mathfrak q}(X)\equiv Q_{\mathfrak q}(X-\tau)-Q_{\mathfrak q}(X),
 \qquad Q_{\mathfrak q}=E_{\mathfrak q}-z_{\mathfrak q}X^{p-1},
 \quad z_{\mathfrak q}=L_{\mathfrak q}([1-u^p]).
\end{equation}
Indeed the logarithm of $W_j$ is $L(j-\tau)-L(j)$ except at
$j=\tau$, where one adds $z_{\mathfrak q}$ since the other factors
multiply to $p$ modulo $\mathfrak q$. The indicator on $G$ is
$X^{p-1}-(X-\tau)^{p-1}$. This includes the case $\tau=1$.
In particular $z_\fq=0$ at an initial Fermat point. Dropping this
term at later stages would require an additional hypothesis.

\subsection{The local system}\label{system}
In this subsystem assume $p\ge11$. Put $N=p-1$, $G=\F_p^\times$, and $V\subset\Z/N$
of size $s\ge1$. Write $\V_V=\Span_{\F_p}\{a\mapsto a^v:v\in V\}$.
Let $\gamma_1,\ldots,\gamma_{p-3}\in\F_p$ be arbitrary, and put
\[
 B=\{i\in\{2,4,\ldots,p-3\}:\gamma_i\ne0\},\qquad b=|B|.
\]
We use the system of \cite[pp.~11--12, (2.1.1)]{Sw}, with $p$ in
place of Sweeney's $\ell$. Let $\Omega(V)$ consist of functions
$\ph,\alpha,f:G\to\F_p$ such that $\ph\equiv0$ or $f\equiv0$,
$\ph$ takes values in $\{0,1,-1\}$, and pointwise
$\ph\ne0\Rightarrow\alpha=0\Rightarrow f=0$.
Require $f\in\V_V$ and, for $1\le j\le p-3$, require $g_j\in\V_V$, where
\begin{equation}\label{q-eq:system}
 g_j(a)=-\gamma_j\ph(a)^ja^j+
 \sum_{\substack{i\in B\\ i>j}}\binom ij\gamma_i\alpha(a)^{i-j}a^j
 +(-1)^j\alpha(a)^{p-2-j}a^{j+1}f(a).
\end{equation}
Write $\tri(s)=s(s+1)/2$. No assumption on a residue curve enters the theorem.

\begin{theorem}\label{q-th:result}
Any of the following hypotheses forces $\Omega(V)=\{(0,0,0)\}$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $s=1$ and $b\ge2$, or $s\ge2$ and $b\ge s^2$.
\item $s=2$ and $b\ge3$. This threshold is optimal even for the
cyclotomic coefficients in Section~\ref{q-sec:example}.
\item $3\le s\le11$ and $b>\tri(s)$. The proof through $s=5$
requires only the small integer determinants given below.
\end{enumerate}
\end{theorem}

\noindent The vanishing bounds in (i) and (ii) have purely algebraic proofs.
For comparison, the sufficient bound in \cite[p.~9 and Proposition~2.1.1]{Sw}
is $2,16,72$ for $s=1,2,3$ and $2^{s-1}s(s-1)^2$ for $s\ge4$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
$s$ &1&2&3&4&5&6&10&11\\
\midrule
Sweeney &2&16&72&288&1280&4800&414720&1126400\\
Here &2&3&7&11&16&22&56&67\\
\bottomrule
\end{tabular}
\end{center}
For $s\ge1$ let $\Threshold(s)$ be the least of the sufficient
thresholds in Theorem~\ref{q-th:result}. Set $\Threshold(0)=1$.
These thresholds are nondecreasing, and $s^2+1$ is always sufficient.
We prove (i) next and (ii)--(iii) in Appendix~\ref{q-sec:two}.

\section{A determinant for the local equations}\label{det}
\subsection{Ranks on fibres}\label{q-rank}
Write $m=\max B$ whenever $b\ge1$. If $\ph\not\equiv0$ then $f\equiv0$.
Put $\eta=\ph^2$. We have $g_m=-\gamma_m\eta a^m$ and for each $i\in B$,
$\eta g_i=-\gamma_i\eta a^i$. Thus
\[
 g_mg_i=\gamma_m\gamma_i\eta a^{m+i}\in\V_{V+V}.
\]
Any one nonzero Fourier coefficient of $\eta$ gives $b$ distinct
indices in $V+V$. Consequently $b\le|V+V|\le\tri(s)$.
We return to equality for $s=2$ in Section~\ref{q-sec:two}.

Assume now $\ph\equiv0$, $b>0$ and the triple is nonzero.
Set $T(a)=-\alpha(a)/a$, $A=\{a:T(a)\ne0\}$, $g_{p-2}=-f$, and
\[
 P_a(X)=\sum_{j=1}^{p-2}g_j(a)X^j,\qquad
 E_a(X)=\sum_{i\in B}\gamma_i a^i X^i .
\]
The rows outside $A$ vanish. For $a\in A$ write $\tau=T(a)$ and
$Q_a=E_a-(f(a)/\tau)X^{p-1}$. Comparing positive coefficients yields
\begin{equation}\label{q-eq:row}
 P_a(X)\equiv Q_a(X-\tau)-Q_a(X)\pmod{\text{constant polynomials}} .
\end{equation}
Indeed the last term in \eqref{q-eq:system} equals $-f(a)\tau^{p-2-j}$,
and $\binom{p-1}{j}=(-1)^j$ in $\F_p$. Each $Q_a$ is even. Thus every
positive even power of $Y$ has coefficient zero in $P_a(\tau/2+Y)$.
The difference of $X^i$ has leading term $-i\tau X^{i-1}$.
In particular the degree of $P_a$ is $p-2$ if $f(a)\ne0$ and $m-1$
otherwise, always odd. The claim also shows that $A$ is exactly the
set of nonzero rows.

Let $W=\Span\{P_a:a\in G\}$, $d=\dim W$. The column space of the
coefficient matrix lies in $\V_V$, so $1\le d\le s$. For $R\ge0$
let $\pi_R$ discard the terms of degrees $\le R$, and define
\[
 B_R=\{i\in B:i-1>R\},\qquad
 \rho_\tau(R)=\dim\Span\{\pi_R P_a:T(a)=\tau\}\quad(\tau\in G).
\]
\begin{lemma}\label{q-lem:rank}
For every integer $R\ge0$,
\[
 \frac{d}{s}|B_R|\ \le\ \frac{|A|}{N}|B_R|\
 \le\ \sum_{\tau\in G}\rho_\tau(R).
\]
\end{lemma}
\begin{proof}
For $C\subset\Z/N$ and $U\subset G$ the matrix $(a^i)_{a\in U,i\in C}$
has rank at least $|U||C|/N$. Indeed, choose $|C|$ independent rows
in the full matrix, which exist by character independence. Every
multiplicative translate is again independent by column scaling.
Its mean intersection size with $U$ is $|U||C|/N$.
Apply this to $C=V$, $U=G\setminus A$. The restriction has kernel of
dimension at least $d$, since it kills the column space. Thus
$|A|/N\ge d/s$.

On a fixed fibre $T=\tau\ne0$, the projected differences of the
monomials $X^i$ for $i\in B_R$ and $X^{p-1}$ (if $p-2>R$) have distinct
leading degrees. Equation~\eqref{q-eq:row} therefore recovers every
$a^i$, $i\in B_R$, by linear maps on the projected row. The rank of
the character matrix on $A$ is at most the sum of the fibre ranks.
Now apply the same averaging bound to $C=B_R$, $U=A$.
\end{proof}
\subsection{Two centres and a degree estimate}
The next argument uses Wronskians of shifted powers, a subject also
studied in \cite{GKP}. We give the details in positive characteristic.
All degrees here are $<p$. Independent polynomials $H_1,\ldots,H_t$
have a nonzero ordinary Wronskian. In fact, passing to a basis of distinct
degrees $k_i$ changes the determinant by a nonzero scalar, and its leading
coefficient is a product of leading coefficients times a Vandermonde
in the $k_i$. Its degree is $\sum k_i-\binom t2$. Before any change of
basis, $\sum\deg H_i-\binom t2$ is an upper bound.

\begin{lemma}[Discarding small degrees]\label{q-lem:cut}
Let $p>2$ and $p>n_1>\cdots>n_d\ge1$ be integers. There exist
$0\le L\le d$ and $0\le R\le(d-L)^2$ such that the degrees $>R$
are exactly $n_1,\ldots,n_L$ and the $2L$ polynomials
\[
 (1+X)^{n_j},\ (1-X)^{n_j}\qquad (1\le j\le L)
\]
are independent modulo the subspace of polynomials of degree $\le R$.
\end{lemma}
\begin{proof}
Begin with $R=0$. If the remaining powers are dependent modulo this
subspace, take a minimal dependent set of $t=u+v$ powers, with $u$
centred at $-1$ and $v$ at $1$. Both numbers are positive since
distinct degrees at one centre are independent modulo the cutoff.
Let $n$ be the largest exponent in the relation and $S$ the sum
of its $t$ exponents, counted with multiplicities. We claim
\begin{equation}\label{q-eq:loss}
 n-R\le uv.
\end{equation}
First suppose their relation has nonzero right hand side of degree
$\le R$. The $t$ powers are then independent as polynomials, by
minimality and uniqueness of the relation up to scaling in the quotient.
Replace one column of exponent $n$ in their Wronskian by this right
hand side. The new determinant is a nonzero scalar multiple of the old
one, with degree at most $S-n+R-\binom t2$.

In the original determinant the order at $-1$ is at least the sum of
the $u$ exponents there minus $\bigl(u(t-1)-\binom u2\bigr)$, since
at most the $u$ largest derivative orders $0,\ldots,t-1$ can be used
there. At $1$ use $v$ in place of $u$. The sum of orders is at least
\[
 S-t(t-1)+\binom u2+\binom v2 .
\]
Comparing with the degree bound gives \eqref{q-eq:loss}.

For an exact relation use the Wronskian of any $t-1$ members. Each
choice gives the same nonzero polynomial up to a scalar. To bound
its degree omit a largest exponent, giving $S-n-\binom{t-1}2$.
For its order at each centre omit a power at the other centre, so the
two orders sum to at least $S-t(t-2)+\binom u2+\binom v2$.
This gives $n\le uv-1$, which suffices.

Raise $R$ to $n$, discarding $h$ distinct exponents. As $u,v\le h$,
the increase is at most $h^2$. Iterate until the remaining powers
are independent in the quotient. The total increase is at most
$\sum h^2\le(\sum h)^2=(d-L)^2$.
\end{proof}
\subsection{Counting the centres}\label{q-count}
Choose a basis $H_1,\ldots,H_d$ of $W$ of strictly decreasing degrees
$n_1,\ldots,n_d$. Suppose
$n_j>R$ exactly for $j\le L$. Select $L$ distinct even integers $r_i>R$
with $\det(\binom{n_j}{r_i})_{i,j\le L}\ne0$ in $\F_p$. Put
$\Delta=\sum_{j\le L}n_j-\sum_{i\le L}r_i$.
\begin{lemma}\label{q-lem:det}
For such a selection one has
\[
 \sum_{\tau\in G}\rho_\tau(R)\le\Delta,\qquad
 b\le \left\lfloor\frac{R+1}2\right\rfloor+\frac{s}{d}\Delta .
\]
The empty selection is allowed when $L=0$.
\end{lemma}
\begin{proof}
Consider the square matrix $M(z)=([Y^{r_i}]H_j(z+Y))_{i,j\le L}$.
Its determinant has degree $\Delta$ because the leading coefficient
is the indicated binomial determinant times the product of the leading
coefficients of the basis. The terms of degree $\le R$ do not contribute.
At $z=\tau/2$, the coefficient vectors in the projected basis of all
rows with $T=\tau$ belong to the kernel, by \eqref{q-eq:row}. A square
polynomial matrix of nullity at least $h$ at a point has determinant
vanishing to order at least $h$ there. Indeed, by a constant invertible
column operation make $h$ columns vanish there and factor the linear
factor from each. The centres are distinct for distinct $\tau$.
Now use Lemma~\ref{q-lem:rank} and $|B\setminus B_R|\le\lfloor(R+1)/2\rfloor$.
\end{proof}

\lead{Proof of Theorem~\ref{q-th:result}\textup{(i)}}
The case $\ph\not\equiv0$ follows from Section~\ref{q-rank}. Otherwise apply
Lemma~\ref{q-lem:cut}. In the space of its $2L$ powers take separately the
even and odd parts of $(1+X)^{n_j}$. Together these are a basis by
independence modulo degree $R$ and $p\ne2$. In each parity take descending
degree pivots. The resulting degrees $r_i$ (even) and $o_i$ (odd) all
exceed $R$. The even pivots give precisely a nonsingular binomial
minor as in Lemma~\ref{q-lem:det}. Each parity has total degree at most
$\sum_{j\le L}n_j$, by elimination or expansion of its nonzero minor.

Write $S=\sum_{j\le L}n_j$. For $L>0$ the Wronskian of all $2L$ powers
has degree $\sum r_i+\sum o_i-\binom{2L}2$. At the two centres its
orders sum to at least $2S-2L(2L-1)+2\binom L2$ by the same calculation
as in Lemma~\ref{q-lem:cut}. Thus
\[
 \Delta+(S-\textstyle\sum o_i)\le L^2,\qquad \Delta\le L^2.
\]
For $L>1$ the second inequality is strict. Equality would require
$S=\sum o_i$, forcing every $n_j$ in this block to be odd since the
odd minor has a nonzero permutation term. The even rows $n_j-1$ then
give distinct leading degrees, so $\Delta=L<L^2$.

With $h=d-L$ we conclude
\[
 b\le h^2+(s/d)L^2\le(s/d)(h^2+L^2)\le sd\le s^2.
\]
Equality for $s>1$ requires $d=s$ and $hL=0$. The case $h=0$ was just
excluded. If $L=0$, $b\le\lfloor(d^2+1)/2\rfloor<d^2$ for $d>1$.
For $s=1$ we have $b\le1$ as required. \hfill$\square$

\begin{corollary}[Arbitrary families of rows]\label{centres}
Let $W$ be any space of dimension $d\ge1$ of polynomials over $\F_p$
of degree at most $p-2$ with zero constant term. For each
$\tau\in G$, let $W_\tau\subset W$ consist of polynomials odd about
$\tau/2$ modulo constants, or any subspace of them. There is a cutoff
$R\ge0$ with
\[
 \left\lfloor\frac{R+1}2\right\rfloor+
         \sum_{\tau\in G}\dim\pi_R W_\tau\le d^2 .
\]
The upper bound may be replaced by $d^2-1$ for $d>1$.
\end{corollary}
\begin{proof}
The polynomial determinant in Lemma~\ref{q-lem:det} uses only the
parity at each centre to bound the sum by $\Delta$. Apply the
preceding choice of minor. The bound is at most
$\lfloor((d-L)^2+1)/2\rfloor+L^2$. For $0<L<d$ this is strictly
less than $d^2$. The endpoint $L=0$ has the same strict inequality
for $d>1$. For $L=d>1$ use $\Delta<L^2$ proved above.
\end{proof}

\subsection{Applying the system to any remaining subspace}\label{residual}
For a $G$-stable subspace $V\subseteq\U$ put
\[
 K_q(V)=\{B\in V:L_\fq(B)=0\text{ for all }\fq\mid q\}.
\]
This kernel is stable and its codimension in $V$ is $s(q,V)$.

\begin{proposition}\label{restrict}
Let $p\ge11$ and $u$ be normalized with every $[U_j]\in V$ and
$u^p\equiv1$ at all primes above $q$. If $b_q\ge\Threshold(s(q,V))$,
then $u\equiv1$ at all of them and every $[U_j]\in K_q(V)$.
\end{proposition}
\begin{proof}
Let $J$ be the active character set on $V$ at $q$.
With common logarithm base $t$, interpolate $j\mapsto L_a(U_j)$
on $G$ and discard its constant. Each column of the coefficient matrix
belongs to $\V_J$. If the residue at $\fq_a$ is $t^{-a\tau_a}$,
\eqref{f-eq:row} gives the difference of the even polynomial
\[
 \sum_{i\in B_q}\gamma_i(\fq)a^i X^i-L_a(1-u^p)X^{p-1}
\]
at $X-\tau_a$ and $X$. The factor $a^i$ follows from the common base
convention. Thus its positive coefficients are \eqref{q-eq:system}
with $\ph=0$, $\alpha(a)=-a\tau_a$, $f(a)=\tau_a L_a(1-u^p)$,
and coefficient $-f$ at $p-2$. In particular $f\in\V_J$.
For $J\ne\varnothing$ Theorem~\ref{q-th:result} gives $\alpha=0$.
If $J$ is empty all rows vanish, and the distinct leading degrees
in \eqref{f-eq:row} with $b_q>0$ give the same conclusion.
Now $u$ reduces to one and each $U_j$ does too.
\end{proof}

\section{Forcing the first reduction}\label{initial}
For this and the next two sections, set
\[
 X_0=(16p\log p)^2,\qquad Y=p^3/225,\qquad
 \cP(X)=\{q=kp+1\le X:q\text{ prime},\ p\nmid k\}.
\]
We use $p\ge10^8$ when $X_0\le X\le Y$ is required. The local
statements apply also to smaller primes subject to the stated
inequalities. For later use we recall the rational function estimate.
For a rational function $R$ of degree $D<q$ with at most $J$ zeros
and poles away from $0,\infty$, suppose $R$ is not a monomial times
a constant. For $\eta\in\F_q^\times$ the number of $Y\in\mu_p$ with $R(Y)^k=\eta$ is at most
\begin{equation}\label{f-eq:cz}
 \max\{(54(q-1)DJ)^{1/3},\,12D\}.
\end{equation}
Apply Corvaja and Zannier \cite[Theorem~2]{CZ} on the projective
line in characteristic $q$ to $Y^p,\eta^{-1}R^k$. They are
multiplicatively independent modulo constants and have nonzero
differentials since $p,k,D<q$. The Euler characteristic parameter
is at most $J$ and the product of degrees is $(q-1)D$. Every counted
point contributes to the gcd sum outside the zeros and poles.

In particular $b_q>0$ whenever $p-2>24$ and
$(p-2)^3>216(q-1)$. Otherwise $2L(j)-kj$ is constant by
\eqref{c-eq:L}, so $((1-X)^2/X)^k$ is constant on
$\mu_p\setminus\{1\}$, contradicting \eqref{f-eq:cz} with
$D=2,J=1$. This applies on $\cP(Y)$ for $p\ge10^8$.

\lead{A test for the odd part}
For a nonnegative integer $s$ say that $(s,X)$ passes the test if there
are integers $1\le N<p$, $H\ge1$ such that
\begin{equation}\label{s-test}
 \begin{gathered}
 (H+1)^N>p^s,\qquad J=N(N+1)/2,\qquad B=HJ,\\
 p-2N>24B,\qquad (p-2N)^3>216(X-1)BJ .
 \end{gathered}
\end{equation}
For $s=0$ use $N=H=1$ throughout the interval. At a single $q$ one
may use $s=s_q^-$ and $X=q$.
\subsection{Eliminating the ordinary first moment}
Suppose $u^p+v^p=1$ is a nontrivial Case II point over $K$, normalized
by $\vp(v)>0$. By Lemma~\ref{f-lem:depth}, for all $j\in\F_p$
\[
 A_j(v)=(1-v\zeta^j)/(1-v),\qquad [A_j(v)]\in\U .
\]
Fix $q=kp+1$ with $p\nmid k$. With $L_a=L_\fq\circ\sigma_a$ in the common
base $t$, denote by $w_a\in\mathbf P^1(\F_q)$ the reduction of
$\sigma_a v$ at $\fq$. Let $E_q$ be the set of active odd exponents.

\begin{proposition}\label{s-odd}
Suppose $1\le N<p$ and a nonzero vector of integers $(c_a)_{1\le a\le N}$
satisfies
\[
 \sum_{a\le N} c_a a^i=0\quad\text{in }\F_p\quad (i\in E_q).
\]
Put $B=\sum a|c_a|$ and $J=\sum_{c_a\ne0}a$. If
\[
 p-2N>24B,\qquad (p-2N)^3>216(q-1)BJ,
\]
then $w_a=0$ for every $a\in G$. The ordinary integer
$\sum c_a a$ may vanish.
\end{proposition}
\begin{proof}
The relation gives $\sum c_a(L_{ba}-L_{-ba})=0$ on $\U$ for every
$b\in G$. Define $H(z,T)=1-zT$ for finite $z$ and $H(\infty,T)=T$,
and put
\[
 R_x(T)=\frac{H(w_x,T)}{H(w_{-x},T^{-1})},\qquad
 F_b(T)=\prod_{a=1}^N R_{ba}(T^a)^{c_a}.
\]
Apply the relation to $[A_j(v)]$ and use $T=t^{bj}$. For fixed $b$,
$F_b(T)^k$ has a fixed nonzero value on at least $p-2N$ roots of unity.
At a pole one removes the leading scalar $-\sigma_xv$.
A singular denominator in $A_j$ is stripped once, independently of $j$.
Each numerator excludes at most one index.

We have $\deg F_b\le2B<q$ and at most $2J$ distinct zeros and poles
away from zero and infinity. If $F_b$ is not a scalar monomial, then
$T^p$ and $\eta^{-1}F_b^k$, with $\eta$ that fixed value, are
multiplicatively independent modulo constants and have nonzero
differentials. Theorem 2 of Corvaja and Zannier \cite{CZ} bounds the
number of such roots by
\[
 \max\{(216(q-1)BJ)^{1/3},\,24B\}.
\]
Indeed the product of the degrees is at most $2(q-1)B$ and the
Euler characteristic parameter is at most $2J$. The two strict
inequalities force every $F_b$ to be a scalar monomial.

The factors themselves must be scalar monomials. For fixed $b$ take
the smallest supported $a$ for which this fails. With $x=ba$ and
$z=w_x,z'=w_{-x}$, remove the leading monomial and scalar at zero.
The coefficient in degree $a$ is
\[
 c_a\bigl(h_1(z')-g_1(z)\bigr),\qquad
 (g_1(z),h_1(z))=
 \begin{cases}(z,z^{-1})&z\in\F_q^\times,\\(0,0)&z=0,\infty.\end{cases}
\]
No later factor contributes there. Since $0<|c_a|<q$, its vanishing
forces either a reciprocal pair in $\F_q^\times$ or two boundary
arguments. Both give monomials, a contradiction.

\lead{Recovering the missing value}
Vary $b$ with one supported $a$ fixed. For every $x\in G$ we have
$R_x(T)=d_xT^{e(x)}$ with the following possibilities.
\[
\begin{array}{c|cccc}
 (w_x,w_{-x}) &(0,0)&(0,\infty),(\infty,0)&(\infty,\infty)&
     (z,z^{-1}),\ z\in\F_q^\times\\ \hline
 e(x)&0&1&2&1
\end{array}
\]
Thus $e(-x)=e(x)$. Set
$D_x(j)=(L_x-L_{-x})(1-v\zeta^j)$. On the regular indices,
\[
 D_x(j)=d'_x+kxe(x)j\quad\text{in }\F_p
\]
for some constant $d'_x$. A reciprocal pair has either no singular
index or one common singular index. Boundary pairs have none after
stripping at poles. Crucially, the exact identity of the initial point
gives
\[
 \sum_{j\in\F_p}D_x(j)=(L_x-L_{-x})(u^p)=0.
\]
The affine function on the right also sums to zero. The formula
therefore holds at the possible missing index, even if that index is
zero. Subtracting the value at zero gives
\begin{equation}\label{s-linear}
 (L_x-L_{-x})(A_j(v))=kxe(x)j\qquad(j\in\F_p).
\end{equation}

\lead{Eliminating the exponents}
The function of $x$ on the left of \eqref{s-linear} at $j=1$ has no
character of exponent one, since $[A_1(v)]\in\U$ and $\U^{(1)}=0$.
Multiply by $x^{-1}$ and sum. Since $k\ne0$ in $\F_p$ we obtain
$\sum_{x\in G} e(x)=0\bmod p$. As an integer this sum is even and
lies in $[0,2p-2]$. Its only possible value is zero. Thus all pairs
are $(0,0)$.
\end{proof}

\begin{corollary}\label{s-pigeon}
Condition \eqref{s-test} for $(s_q^-,q)$ implies the boundary conclusion.
For all sufficiently large $p$, the condition for $(S^-,X_0)$ holds if
\[
 \boxed{\displaystyle S^-\le 0.13\,p^{1/4}/(\log p)^{3/2}.}
\]
\end{corollary}
\begin{proof}
Map the $(H+1)^N$ vectors in $\{0,\ldots,H\}^N$ to their $s_q^-$
moments. A collision yields a nonzero difference allowed in
Proposition~\ref{s-odd}. Its two sums are at most $HJ$ and $J$.
For the asymptotic assertion take $H=49$, $L=\log p$ and
$N=\lfloor S^-L/\log 50\rfloor+1$. Then $N\le
(0.13/\log 50+o(1))p^{1/4}/\sqrt L$ and $B=o(p)$.
The limsup of $216(X_0-1)BJ/(p-2N)^3$ is bounded by
\[
 \frac{216\cdot256\cdot49}{4}\left(\frac{0.13}{\log 50}\right)^4<1.
\]
\end{proof}
This proof uses the exact $p$th power identity only at the initial
point. At later stages a stripped logarithm can be nonzero.

\section{Combining the rows at different primes}\label{pooled}
Throughout Sections~\ref{pooled} and~\ref{orbits} take $p\ge10^8$,
$X_0\le X\le Y$, and put $\omega=p\log p/\sqrt X\le1/16$.
Here $X_0\le Y$ follows from $240\log p<\sqrt p$. Dedekind GRH
means that every nontrivial zero in the open critical strip of the
Dedekind zeta function of every number field lies on the critical
line. We use it to locate primes. Only the analytic statements of
these two sections require the size assumptions on $p$ and $X$.
In particular Theorem~\ref{direct} has its own hypotheses.

\subsection{The smoothed prime ideal estimate}
We prove an estimate over intermediate unramified fields
to measure the effect of prescribing zero components. For a number
field $E$ put
\[
 \Psi_E(Z)=\sum_{N\mathfrak a\le Z}\Lambda_E(\mathfrak a)(Z-N\mathfrak a),
\]
where the weight of a prime power is the log norm of its prime.
We count prime ideals of degree one away from $p$, with individual
weight $(Z-N\mathfrak l)\log N\mathfrak l/Z^2$.

\begin{lemma}\label{s-mass}
Assume Dedekind GRH. Let $F/K$ be unramified at finite places of
degree $D$, $Z\ge(16Dp\log p)^2$, and $\nu=Dp\log p/\sqrt Z$.
The degree-one primes of $F$ of norm at most $Z$ away from $p$
have total weight at least $1/2-1.1\nu$.
For a cyclic extension $E/F$ of degree $p$, the weight splitting
completely in $E$ is at most
\[
 \frac1{2p}+0.6\nu\quad\text{if unramified},\qquad
 \frac1{2p}+1.2\nu\quad\text{if its relative discriminant divides }(p)^p .
\]
\end{lemma}
\begin{proof}
Put $A_0=Dp\log p$. The log discriminant $H_F$ is at most $A_0$.
In the two cases $H_E$ is at most $pA_0$ or $2pA_0$ by the tower
formula. For either field $M$, with degree $n_M$ and the indicated
majorant $A_M$ for $H_M$, we have $n_M\le A_M$. Dropping negative
terms from \cite[Theorem 1.1]{GM} gives
\begin{align*}
 |\Psi_M(Z)-Z^2/2|
 &\le Z^{3/2}(0.5375 H_M+5.3879)+n_MZ\log Z\\
 &\qquad+ Z(1.0155 H_M+8.3419)+H_M+4\\
 &<0.6 A_M Z^{3/2}.
\end{align*}
Indeed $A_M\ge18\cdot10^8$ and $\sqrt Z>10^{10}$, so division by
$A_M Z^{3/2}$ bounds the coefficient by
$0.5375+6/A_M+(\log Z+2)/\sqrt Z+2/Z^{3/2}<0.6$.
Splitting primes are bounded above by $\Psi_E(Z)/(pZ^2)$.

For the lower bound, discard all terms above rational primes at most
$w=\sqrt Z$. Each prime ideal contributes at most $Z\log Z$ before
normalization, including all its powers. For $w\ge10^{10}$ one has
$\pi(w)\le4w/\log w$. In fact the central binomial coefficient gives
$\vartheta(2n)-\vartheta(n)\le2n\log 2$ for the sum of logarithms of
primes. Summing at powers of two gives $\vartheta(w)\le4w\log2$.
Separate primes at $w^{3/4}$ and use
$w^{-1/4}\log w+(16/3)\log2<4$. Hence the total loss is at most
\[
 n_F Z\log Z\,\pi(w)/Z^2\le 8Dp/\sqrt Z<0.5\nu.
\]
Only unramified degree-one prime ideals to the first power remain,
which proves the lower bound.
\end{proof}

\lead{Which extensions occur}
For $B\ne0$ in $\U$ the extension $K(B^{1/p})$ is unramified.
For $\zeta$ or a nontrivial $[C_i]$ the defining unit gives the
discriminant bound from $T^p-\text{unit}$. The bound for units
also works after base change whenever the extension still has degree $p$.

\begin{lemma}\label{f-lem:three}
Under Dedekind GRH, for every $0\ne B\in\U$ and $0\ne C\in\CC$
there exists a prime ideal $\fq$ over some $q\in\cP(X)$ such that
$L_\fq(B)L_\fq(C)\ne0$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{s-mass} to $F=K$ and $Z=X$. Discard the primes
splitting in any of the extensions defined by $B,C,\zeta$. These
are all of degree $p$, and a representative for $C$ is a unit.
The last test excludes $p\mid k$ since $L_\fq(\zeta)=k$. The remaining
normalized weight is at least
\[
 \tfrac12-1.1\omega-\alpha-2\beta>0,\qquad
 \alpha=\tfrac1{2p}+0.6\omega,\quad \beta=\tfrac1{2p}+1.2\omega .
\]
This requires no independence of the three classes.
\end{proof}

\subsection{A constraint at a fixed step of descent}
Write $\cA(X)$ for the members of \eqref{d-eq:family} satisfying
$u^p\equiv1$ at every prime over $\cP(X)$. We use the same set of
primes at each step.
\begin{theorem}\label{f-th:pool}
Assume Dedekind GRH. For a normalized member of $\cA(X)$, if $d(u)>0$
then $h\le d(u)^2$, with strict inequality for $d(u)>1$.
If $d(u)=0$ then $u$ reduces to one above every $q\in\cP(X)$.
\end{theorem}
\begin{proof}
Let $\W$ be the span of $P_{\mathfrak q}$ for all primes above $\cP(X)$, and $d=\dim\W$.
The evaluation map on the dual of $\langle[U_j]\rangle$ followed
by interpolation and removal of constants is injective since
$[U_1]=0$. Lemma~\ref{f-lem:three} shows that the evaluations on
$\cP(X)$ span this dual, whence $d=d(u)$. No Galois stability of this
particular span is required.

Suppose $d>0$. Call $\mathfrak q$ active if $P_{\mathfrak q}\ne0$.
The matrix of all $\gamma_i(\mathfrak q)$ at active primes has rank
$h$. In fact fix a nonzero $[U_j]$. For each nonzero $C\in\CC$,
Lemma~\ref{f-lem:three} supplies one prime detecting both $[U_j]$ and
$C$. Thus the active evaluations separate $\CC$.

For $R\ge0$ let $\pi_R$ discard terms of degree $\le R$. Group the
active rows by their nonzero $\tau$. Let $\rho_\tau(R)$ be the
dimension of the span of their projections for this $\tau$.
For a fixed $\tau$ the differences of even powers $X^i$, including
$i=p-1$, have distinct leading degrees $i-1$ with nonzero leading
coefficients $-i\tau$. Thus all coefficients $\gamma_i$ with $i-1>R$
are recovered by a linear map on each projected group. We obtain
\[
 h\le \left\lfloor(R+1)/2\right\rfloor+\sum_{\tau\ne0}\rho_\tau(R).
\]
Every row is odd about $\tau/2$ modulo constants by \eqref{f-eq:row}.
Corollary~\ref{centres} bounds the right side for a suitable $R$,
with strict inequality for $d>1$. Finally if $d=0$ and $\tau\ne0$, the same
distinct leading degrees force every $\gamma_i$ to be zero, contrary to $b_q>0$
from Section~\ref{initial}.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{rankmain}]
The odd test at $X_0$ and Proposition~\ref{s-odd} put the initial
point in $\cA(X_0)$. Choose a normalized member of smallest $n$.
If $r^2<h$, Theorem~\ref{f-th:pool} forces $d(u)=0$ and the required
reductions are one. Lemma~\ref{d-lem:family} gives a contradiction.
The same proof allows $r^2=h$ for $r>1$.
Under Vandiver we have $S^-=0$ and $r\le\iota$ by
Lemma~\ref{irrunits}. The displayed hypothesis in the theorem gives
$r^2<h$ by \eqref{f-eq:h}. Case~I follows from
Proposition~\ref{d-prop:first}, since $\iota<\sqrt{p/2}$.
\end{proof}

In particular, for sufficiently large $p$, the two conditions
\[
 r^2+\iota\le(p-3)/2,\qquad
 S^-\le 0.13\,p^{1/4}/(\log p)^{3/2}
\]
suffice for Case~II under Dedekind GRH by Corollary~\ref{s-pigeon}.
If $r\le 1$, the strict rank bound follows from $h\ge2$ via $C_2,C_4$.
For larger $r$ the equality case is covered. Case~I also follows from
Proposition~\ref{d-prop:first} for these parameters.
The condition on $S^-$ can be imposed on $r^+$ instead.

\lead{A bound for individual orbits}
For $u$ as in Theorem~\ref{f-th:pool}, let $d_q$ be the rank of
$(L_\fq(U_j))_{\fq\mid q,j\in G}$ and $\delta_q$ its fraction of
nonzero rows. The active rows of the coefficient matrix of the $C_i$
have rank at least $\delta_q b_q$ by the translate argument of
Lemma~\ref{q-lem:rank}. Apply the proof of Theorem~\ref{f-th:pool}
to those rows alone, with this lower bound in place of $h$. Thus
$\delta_q b_q\le d_q^2$. If every $[U_j]$ belongs to a stable space
$V$, the columns in the common base lie in a space of $s(q,V)$
characters. Restricting to the zero rows has rank at least
$(1-\delta_q)s(q,V)$ on this space. Hence
\begin{equation}\label{localrank}
 \delta_q b_q\le d_q^2\le\delta_q^2s(q,V)^2 .
\end{equation}
This proves the simpler sufficient test $b_q>s(q,V)^2$ without
the refinements of Theorem~\ref{q-th:result}.

Set $w(q)=(p-1)(X-q)\log q/X^2$. If $d(u)>0$ fix a nonzero $[U_j]$.
For each nonzero $[C_i]$, the proof of Lemma~\ref{f-lem:three}
gives weight at least $1/2-1.1\omega-\alpha-2\beta$ on prime ideals
detecting both classes. Summing over $i$ gives a lower bound for
$\sum_q w(q)\delta_q b_q$. The upper bound on the total weight is
$1/2+0.6\omega$ by Lemma~\ref{s-mass} and its proof. Therefore
\[
 \frac{\sum_{q\in\cP(X)} w(q)d_q^2}{\sum_{q\in\cP(X)}w(q)}
 \ge h\frac{1/2-1.1\omega-\alpha-2\beta}{1/2+0.6\omega}.
\]
At $X=Y$ this is at least $(1-142\log p/\sqrt p)h$, since the
relative loss is at most $9.4\omega+3/p$.

\section{Selecting orbits and reducing the remaining dimension}\label{orbits}

\begin{theorem}[Direct selection]\label{direct}
Let $\mathcal T$ be any finite set of split primes whose orbits
generate $A$. Suppose a Case~II point must satisfy $u^p\equiv1$ above
every $q\in\mathcal T$ and $b_q\ge\Threshold(s_q)$ for all $q$ in
the set. Then Case~II is impossible. This statement needs only
$p\ge11$ and no analytic input.
\end{theorem}
\begin{proof}
Use the subfamily of \eqref{d-eq:family} defined by the specified
congruences. For a normalized member Proposition~\ref{restrict}
kills all the evaluations and gives $u\equiv1$ everywhere required.
Generation forces every $[U_j]$ to vanish. Lemma~\ref{d-lem:family}
contradicts minimality of $n$.
\end{proof}

An alternative for small explicit examples is
Theorem~\ref{c-actual} in Appendix~\ref{moments}. It applies moment
tests to the successive kernels, with no size assumption on the primes.

\begin{theorem}\label{s-main}
Assume GRH for Dedekind zeta functions. Suppose $S^2<h$ and set
\[
 \alpha=\frac1{2p}+0.6\omega,\qquad
 \beta=\frac1{2p}+1.2\omega,\qquad
 g=\frac12-1.1\omega-\beta-\frac{\beta h}{h-S^2}.
\]
If $g>\alpha$, the primes of $K$ over the set
$\{q\in\cP(X): b_q>S^2\}$ generate $A$.
It suffices to use at most $r$ rational primes when $r>0$.
When $r=0$ the maximum over the empty support is taken to be zero.
More precisely, at most $\ell$ suffice if $\ell\ge\max_i r_i$ and
\begin{equation}\label{s-sample}
 \sum_{i\in I_*}\binom{\ell}{r_i-1}
          \left(\frac{\alpha}{g}\right)^{\ell-r_i+1}<1 .
\end{equation}
If $(S^-,X)$ passes \eqref{s-test}, these primes give the joint descent,
excluding Case~II.
\end{theorem}
\begin{proof}[Proof of Theorem~\ref{s-main}]
Use Lemma~\ref{s-mass} with $F=K$, $Z=X$. Excluding $L_\fq(\zeta)=0$
costs at most $\beta$, since $L_\fq(\zeta)=k$. For rational primes use
the total weight of the orbit,
\[
 w(q)=(p-1)(X-q)\log q/X^2.
\]
Each of the $h$ nonzero classes $[C_i]$ is missed on weight at most
$\beta$. Thus
\[
 \sum_{q\in\cP(X)} w(q)(h-b_q)\le h\beta .
\]
Discard $q$ with $b_q\le S^2$. Their total weight is at most
$h\beta/(h-S^2)$, so the surviving weight is at least $g$.
If these orbits do not generate $A$, they all annihilate a fixed
$0\ne B\in\U$. The unramified bound in Lemma~\ref{s-mass} limits their
weight to $\alpha$, a contradiction. A basis can be extracted using
at most $r$ orbits.

\lead{Counting orbits}
Sample $\ell$ surviving rational primes independently with replacement
in proportion to their weights. Fix $i\in I_*$. As long as the
directions already sampled in $(\U^{(i)})^\vee$ span a proper subspace,
choose a nonzero $B\in\U^{(i)}$ annihilated by that span. The next
orbit fails to increase the span with conditional probability at most
$\alpha/g$. Indeed all its evaluations must miss $B$, and vanishing
on $B$ is an orbit condition. If full dimension is never attained,
at least $\ell-r_i+1$ specified failures occur for some choice of
positions. The chain rule and a union bound give
$\binom{\ell}{r_i-1}(\alpha/g)^{\ell-r_i+1}$ as an upper bound.
Sum over $i$. If \eqref{s-sample} holds, a successful choice exists.
Character idempotents separate the directions in the span of complete
orbits, so they generate $A$. Repeated primes can be removed.
The odd test implies the required initial reductions by
Corollary~\ref{s-pigeon}. Apply Theorem~\ref{direct} since
$b_q>S^2\ge s_q^2$.
\end{proof}

\begin{corollary}\label{s-simple}
Under the same GRH input the following sufficient conditions hold.
\begin{enumerate}
\item Throughout the range for $X$, $S^2\le(1-4\omega)h$ implies
$g>\alpha$. At $X=X_0$ this allows $S^2\le3h/4$.
\item At $X=Y$, if $r_i\le1$ for all $i$ and $S^2\le(1-6\omega)h$,
at most four rational primes suffice, and at most two for all
sufficiently large $p$. The odd test is still required for descent.
\item For $10^8\le p<2^{31}$, using \cite{HHO}, a single rational prime
$q\le Y$ satisfies $b_q>S^2$, passes the odd test and has an orbit generating $A$.
\end{enumerate}
\end{corollary}
In the last assertion, it is the full orbit of primes \emph{over} $q$
that generates.
\begin{proof}[Proof of Corollary~\ref{s-simple}]
Throughout, $1/(2p)<0.001\omega$ since $\omega\ge15\log p/\sqrt p$.
If $S^2\le(1-4\omega)h$, then
\[
 g\ \ge\ \tfrac12-2.3\omega-\tfrac1{2p}-1.201/4
 \ >\ \alpha\qquad(\omega\le1/16).
\]
At $X=Y$ one has $\omega=15\log p/\sqrt p<0.028$. With the stronger
$1-6\omega$ hypothesis, $g>0.23$ and $\alpha/g<3\omega$.
When $r_i\le1$, the sum in \eqref{s-sample} is at most $S(3\omega)^\ell$.
For $\ell=4$ this is bounded by
\[
 \sqrt{p/2}\,(45\log p/\sqrt p)^4<1.
\]
The expression decreases from $p=10^8$. For $\ell=2$ the analogous
bound tends to zero.

Finally, \cite[pp.~1--3]{HHO} gives $r^+=0$ and $\iota\le9$ over the
stated interval. Lemma~\ref{irrunits} gives $S\le9$, $r_i\le1$,
and $S^2<h/2$ by $h\ge(p-3)/2-9$. At $X=Y$,
\[
 g-9\alpha\ \ge\ \tfrac12-1.1\omega-3\beta-9\alpha>0.21 .
\]
This proves the assertion for $\ell=1$. If $S=0$ the surviving
weight is still positive.
\end{proof}
This proves the portion $10^8\le p<2^{31}$ of Theorem~\ref{range}
with Dedekind GRH, using Proposition~\ref{d-prop:first} for Case~I.

\subsection{Two stages of successive restriction}\label{stages}
The odd character test is needed only long enough to trivialize the
classes $[A_j(v)]$. The primes used to bound the later quotient classes
can then be chosen from a larger interval.
\begin{theorem}\label{s-successive}
Assume Dedekind GRH and $p\ge10^8$.
The following two finite procedures together suffice to exclude Case II.
\begin{enumerate}
\item Begin with $V=\U^-$. At a prime $q\in\cP(Y)$ for which
$(s(q,V),q)$ passes \eqref{s-test}, replace $V$ by $K_q(V)$.
It suffices to reach a space for which the number of supported
characters $s$ passes \eqref{s-test} at $X_0$, that is, $(s,X_0)$ passes.
\item Restart with $V=\U$. At a prime $q\in\cP(Y)$ with
$b_q\ge\Threshold(s(q,V))$, replace $V$ by $K_q(V)$. It suffices to reach
$(\dim V)^2<h$, or equality with $\dim V>1$. Alternatively, it suffices to reach a space with
$S_V^2\le(1-60\log p/\sqrt p)h$, where $S_V$ counts its characters.
\end{enumerate}
Either procedure may require zero replacements. Only steps decreasing
dimension need to be considered.
\end{theorem}
\begin{proof}
Each kernel above is stable since the whole orbit is used.
In the first procedure $V$ contains the odd projections of every
$[A_j(v)]$. Hence the proof of Proposition~\ref{s-odd} works with the
active support on $V$. At a passing prime we get $v\equiv0$ throughout
the orbit. All evaluations of $[A_j(v)]$ there vanish, so the odd
projections survive in the kernel by stability of the full kernel.
At the stopping point the argument applies at every prime of
$\cP(X_0)$. These orbits generate $A$ by Lemma~\ref{s-mass} since
$1/2-1.1/16-\beta>\alpha$ at $X_0$. Thus $[A_j(v)]=0$ for all $j$.
Using $c_1=1$ in the proof of Proposition~\ref{s-odd} now forces the
boundary throughout $\cP(Y)$.

Use the descent family with this last, fixed set of primes. For
\emph{any} normalized member, start the second procedure anew.
Inductively $[U_j]\in V$ for all $j$. Proposition~\ref{restrict}
proves the induction step. At the dimension stopping point
Theorem~\ref{f-th:pool} forces every $[U_j]$ to vanish.
For the alternative stopping point apply the weight proof of
Theorem~\ref{s-main} at $Y$ to $V$ alone. It separates $V$ by orbits
with $b_q>S_V^2$, where all the rows vanish as just shown.
Theorem~\ref{f-th:pool} now supplies all the reductions needed for
Lemma~\ref{d-lem:family}. Choose $n$ minimal to conclude.
\end{proof}
\lead{One useful prime can suffice}
Once the first procedure succeeds, even a single $q\in\cP(Y)$ with
$b_q>s_q^2$ and $(r-s_q)^2<h$ suffices for the second.
For instance, if $m=\lfloor\sqrt{h-1}\rfloor$ and $m<r\le2m$, it is
enough to find one such rank-test prime with $r-m\le s_q\le m$.
Its orbit need not generate $A$.

\lead{What the weight test cannot prove}
By Lemma~\ref{s-mass}, weight greater than $\alpha$ suffices for
generation. The following obstruction concerns the more conservative
test with $\beta$, obtained by using the general discriminant bound
for every class.
\begin{proposition}\label{s-barrier}
Set $M=\lfloor\sqrt{h-1}\rfloor$. If $S>M$ then
\[
 \sum_{\substack{q\in\cP(X)\\b_q>s_q^2}}w(q)
      \ \le\ \frac{S\alpha}{S-M}.
\]
In particular the sufficient test with threshold $\beta$
cannot succeed when $S\ge\beta M/(\beta-\alpha)$.
\end{proposition}
\begin{proof}
Fix one nonzero class in each supported component. A prime counted
on the left misses at least $S-M$ of these, since $s_q^2<b_q\le h$.
Each class can be missed on weight at most $\alpha$. This
test asks for weight strictly greater than $\beta$.
\end{proof}
This is a limitation of that sufficient weight test. Direct generation
by a small exceptional set is still possible in principle.

\section{Short relations without an analytic hypothesis}\label{short}
A different test applies directly to every normalized member of
$\mathcal A$, without requiring a separate initial reduction. Here
$p\ge5$ and $q=kp+1$ is prime, with no restriction on $k$ beyond
this equality. We use the common base of \eqref{d-eq:equiv}.

\begin{theorem}[Local criterion]\label{d-th:short}
Suppose $1\le N<p-1$ and integers $c_1,\ldots,c_N$, not all zero,
give a relation
\[
 \sum_{a=1}^N c_a L_a|_\U=0\quad\text{over }\F_p .
\]
Define $D=\sum_{a=1}^N a|c_a|$ and
$J_N=\sum_{a=1}^N(a+\varphi(a))$, with $\varphi$ Euler's totient.
Suppose that
\begin{equation}\label{d-eq:test}
 p-N-1>12D,\qquad (p-N-1)^3>54(q-1)D J_N.
\end{equation}
Then every normalized $u\in\mathcal A$ reduces to $1$ at all primes
over $q$. In particular, $L_b([U_j])=0$ for all $b,j\in G$.
\end{theorem}

\begin{proof}
Fix $b\in G$, set $w_a=u\bmod\mathfrak q_{ab}\in\mathbf P^1(\F_q)$
and write
\[
 F_a(X)=
 \begin{cases}
 (1-w_a X^a)/(1-X^a)& w_a\ne\infty,\\
 X^a/(1-X^a)&w_a=\infty .
 \end{cases}
 \qquad R(X)=\prod_{a=1}^N F_a(X)^{c_a}.
\]
For $X=t^{bj}$ with $j\ne0$, all denominators are nonzero since
$1\le a<p$. For each $a$, exclude the at most one such $j$ where
the numerator vanishes. For the remaining $j$,
\[
 L_{ab}([U_j])=\ell(F_a(X))-d_a,
\]
where $d_a$ is independent of $j$. Indeed for a finite reduction
$W_j$ is a unit with the displayed residue. At a pole divide $W_j$
by $-u$ before reducing, and divide $W_1$ by the same factor.
The stripped logarithm of the denominator is allowed even when its
ordinary reduction vanishes. This handles $j=1$ as well whenever
it is retained.

By Lemma~\ref{d-lem:family} and \eqref{d-eq:equiv}, the same $c_a$ give
a relation on these values. Consequently $R(X)^k=\eta$ for a fixed
$\eta\in\F_q^\times$ on at least $p-1-N$ distinct $p$th roots of unity.

Suppose some $w_a\ne1$ with $c_a\ne0$, and take the least such
index $a_0$. Remove the monomial at zero by writing $R=X^e R_0$ with
$R_0(0)=1$. The coefficient at $X^{a_0}$ in $R_0$ is
\[
 c_{a_0}(1-w_{a_0})\quad\text{if } w_{a_0}\ne\infty,
 \qquad c_{a_0}\quad\text{if }w_{a_0}=\infty .
\]
It is nonzero since $|c_{a_0}|\le D<p<q$. Thus $R$ is not a
monomial times a constant. Its degree is at most $D$, since each
$F_a$ has degree at most $a$.

Apply Corvaja and Zannier \cite[Theorem~2, p.~1929]{CZ} on
$\mathbf P^1_{\overline{\F}_q}$ to
\[
 f=X^p,\qquad g=\eta^{-1}R^k .
\]
They are multiplicatively independent modulo constants, since $R$
has a zero or pole outside $\{0,\infty\}$. Both differentials are
nonzero. Indeed $p,k<q$ and a nonconstant rational function of degree
less than $q$ cannot be inseparable in characteristic $q$.
Let $S$ be the union of their zeros and poles. Apart from $0,\infty$,
the numerators contribute at most $\sum_{a\le N}a$ points. All other
points are roots of unity of orders at most $N$, contributing at most
$\sum_{a\le N}\varphi(a)$. Hence $\chi=|S|-2\le J_N$.

Each retained $X$ contributes at least one to the gcd sum outside $S$.
The cited theorem therefore gives
\begin{align*}
 p-1-N
 &\le \sum_{x\notin S}\min\{v_x(1-f),v_x(1-g)\}\\
 &\le\max\left\{3\sqrt[3]{2\,\deg f\,\deg g\,\chi},
                      12\frac{\deg f\,\deg g}{q}\right\}\\
 &\le\max\left\{\sqrt[3]{54(q-1)D J_N},12D\right\}.
\end{align*}
This contradicts \eqref{d-eq:test}. Hence for every $b$ one has
$w_a=1$ whenever $c_a\ne0$. Fix any one such $a$ and vary $b$ to
cover all primes over $q$. Then each $W_j$ reduces to $1$ at every
one of them, giving the last assertion.
\end{proof}

\begin{corollary}[Closing the descent]\label{d-cor:descent}
Suppose that the classes of primes over a set of split primes $q$
generate $\Cl(K)/p\Cl(K)$ and that each $q$ admits a relation passing
Theorem~\ref{d-th:short}. Then $\mathcal A$ is empty.
\end{corollary}
\begin{proof}
Otherwise choose normalized $u\in\mathcal A$ of smallest $n$.
At every indicated prime all $U_j$ are units reducing to $1$, hence
are local $p$th powers by Hensel's lemma. The Frobenius elements there
are trivial on each unramified extension $K(U_j^{1/p})/K$. The
generation hypothesis and Artin reciprocity give $[U_j]=0$ globally.
Now use Lemma~\ref{d-lem:family} with $j=2$ to contradict minimality.
\end{proof}

\subsection{Finding relations from the dimension}
\begin{lemma}\label{d-lem:lattice}
Fix a split $q$ and $1\le N<p-1$. Let $s$ be the dimension of
the span of $L_1|_\U,\ldots,L_N|_\U$. There is a nonzero integer
relation as in Theorem~\ref{d-th:short} of weight
\[
 D\le A_N(s,p):=\left((N!)^2p^s\right)^{1/N}.
\]
In particular $s$ can be replaced by $r$.
\end{lemma}
\begin{proof}
The kernel $\Lambda$ of
$\Z^N\to\U^*$, $(c_a)\mapsto\sum c_a L_a|_\U$,
has index $p^s$. The symmetric convex body $\sum a|c_a|\le H$
has volume $2^N H^N/(N!)^2$, by changing variables and summing
the volumes of the $2^N$ simplices. Minkowski's convex body theorem
gives a nonzero lattice vector for every $H>A_N(s,p)$. The weight
takes integer values, so passing to the endpoint is legitimate.
\end{proof}

\begin{proposition}\label{d-prop:small}
Suppose the prime ideals of $K$ of prime norm at most $Q$ generate
$\Cl(K)/p\Cl(K)$. If there is an integer $1\le N<p-1$ with
\begin{equation}\label{d-eq:small}
 12 A_N(r,p)<p-N-1,\qquad
 54 Q J_N A_N(r,p)<(p-N-1)^3 ,
\end{equation}
then Case~II is impossible.
\end{proposition}
\begin{proof}
The prime above $p$ is principal. Every other prime ideal of prime
norm lies over a split rational prime since $K/\Q$ is Galois.
Use Lemma~\ref{d-lem:lattice} separately at each such rational prime,
then Theorem~\ref{d-th:short} and Corollary~\ref{d-cor:descent}.
\end{proof}

\subsection{A direct test for the remaining finite examples}\label{empty}
Let $H=(\F_q^\times)^p$ and $\D=H\cap(1-H)$. The condition
$\D=\varnothing$ means that the Fermat curve over $\F_q$ has no
nontrivial point.
\begin{proposition}\label{initial-empty}
Suppose $p\ge11$, $\D=\varnothing$, $b_q\ge\Threshold(s_q)$ and the
primes above $q$ generate $A$. Then Case~II is impossible.
\end{proposition}
\begin{proof}
At an initial point the reduction $w$ of $u$ at any of these primes
is $0,\infty$ or a $p$th root of unity. Otherwise $w^p\in\D$.
As in Proposition~\ref{restrict} the positive coefficients of the
rows $j\mapsto L_a(U_j)$ lie in the span of the active characters.
For $w\in\mu_p$ the previous formula has $f=0$ at the initial point.
For $w=0$ or $\infty$ the row modulo constants in $j$ is respectively
$-L(aj)$ or $-L(aj)+kaj$. These give the first term of
\eqref{q-eq:system} with $\ph=1$ or $-1$ and $\alpha=0$.
With $\ph=0$ on the other rows we get a triple of the stated system.
Theorem~\ref{q-th:result} forces zero, so $u$ reduces to one
throughout. If $s_q=0$ all coefficients already vanish, and the same
conclusion follows directly from $b_q>0$.
Now use the family with $u^p\equiv1$ above $q$ and
Proposition~\ref{restrict} at every step, as in Theorem~\ref{direct}.
\end{proof}

\section{A finite interval without ERH}\label{d-sec:range}

\begin{theorem}\label{d-th:range}
For every odd prime $p<163\,577\,356$ there are no nontrivial solutions
of $x^p+y^p=z^p$ over $\Z[\zeta_p]$, or equivalently over $\Q(\zeta_p)$.
\end{theorem}

This proof is independent of ERH. We specify the published computational
inputs and the additional computations separately. We use the bound in the
abstract of Buhler and Harvey \cite{BH}. The expression
$39\cdot2^{22}$ appearing in the literature gives $163\,577\,856$.
We retain the smaller endpoint.
\lead{The input on detecting primes}
For each $5\le p<163\,577\,356$ let $q_0$ be the smallest prime
congruent to $1$ modulo $p$. We use the following two facts.
\begin{enumerate}
\item $r=\iota\le7$. This follows from the class group computation
in \cite[pp.~1--3]{HHO} and the irregularity counts of
\cite[Table~1]{BH}. In particular, the first index-eight example in
\cite{HHO} is above our entire range.
\item For each $i\in I$, the unit $C_i$ in \eqref{units} is detected at a prime above $q_0$. Here we use
the explicit statement of \cite[Section~4, p.~5]{BH} about the least
prime for every irregular pair. Their two implementations are described
in their Section~6. We do not repeat this computation.
\end{enumerate}

We justify the translation of the second input. If $t$ has order $p$
modulo $q_0$ and $e_a$ is the least positive residue of $a^{p-1-i}$
modulo $p$, write
\[
 V_i(t)=\prod_{a=1}^{(p-1)/2}(t^{a/2}-t^{-a/2})^{e_a}.
\]
Halves in exponents of $t$ are taken modulo $p$. This accounts for
the correction in \cite[Section~7]{HHO}. The expression with $a$
in place of $a/2$ is $V_i(t^2)$ and has the same nonvanishing test,
since $t^2$ also has order $p$ and the corresponding units are
eigenvectors. In fact, at the reduction $\zeta\mapsto t$,
\[
 V_i(t)^2\equiv C_i(t)^{-1}\quad
              \text{in }\F_{q_0}^\times/(\F_{q_0}^\times)^p .
\]
Indeed $(t^{a/2}-t^{-a/2})^2=-(1-t^a)(1-t^{-a})$,
$e_{p-a}=e_a$, the sign is a $p$th power and $\sum_{a=1}^{p-1}e_a=0$
modulo $p$. Thus $V_i(t)^{(q_0-1)/p}\ne1$ detects $[C_i]$.

By Lemma~\ref{irrunits}, these classes lie in
$\U$ and have distinct characters $i$. Since $r=\iota$, they give a
basis. Each $L_1([C_i])$ is nonzero for a fixed choice of root,
since changing roots multiplies it by a nonzero scalar. The matrix
of the $L_a$ on this basis has columns $(a^i L_1([C_i]))_{a\in G}$,
which are independent by the independence of distinct characters.
Hence the primes over $q_0$ generate $\Cl(K)/p\Cl(K)$. This last
conclusion is what allows us to work with a single small rational prime.

As a check on normalization, \texttt{unit\_check.py} compares the
two half-products with the full unit products at the least split
prime for $32$ irregular pairs. The proof of the translation above
applies uniformly to all pairs.

\begin{proof}[Proof of Theorem~\ref{d-th:range}]
First let $100\,000<p<163\,577\,356$. We bound $k_0=(q_0-1)/p$
for every prime in this interval, regardless of irregularity.
Take $N=22$ and $J_{22}=403$ in Proposition~\ref{d-prop:small}.
The last column bounds $A_{22}(7,P)$ at the lower endpoint $P$.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Interval & Prime count & Cap $K_0$ on $k_0$ & $\lceil A_{22}(7,P)\rceil$\\
\midrule
$(100\,000,125\,000)$ & $2\,142$ & 96 & 3197\\
$[125\,000,200\,000)$ & $6\,250$ & 144 & 3432\\
$[200\,000,163\,577\,356)$ & $9\,145\,813$ & 314 & 3985\\
\bottomrule
\end{tabular}
\end{center}
At each endpoint we have verified
\[
 12A_{22}(7,P)<P-23,\qquad
 54(K_0P+1)\cdot403\cdot A_{22}(7,P)<(P-23)^3 .
\]
The right-to-left ratios increase with $P$ for fixed $K_0$ since
$A_{22}(7,P)$ grows as $P^{7/22}$. Thus Case~II is excluded by the
two inputs above. Case~I follows from $9\cdot10<p-2$.

For the table, sieve the odd primes $p$ by Eratosthenes. For even
$k$ in increasing order take $n=kp+1$ and $b=2^k\bmod n$. A witness
satisfies $b^p=1\bmod n$ and $\gcd(b-1,n)=1$. Every prime divisor
of $n$ then has multiplicative group containing an element of order
$p$, so exceeds $p$. Since $k<p$, this proves $n$ prime and
$k_0\le k$. The separate program \texttt{split\_bound.cs} finds a witness in
the stated bounds in all $9\,154\,205$ cases. Independently
\texttt{split\_check.py} finds the least $k$ by FLINT primality tests.

\lead{Smaller primes}
For $5\le p\le100\,000$ we allow either \eqref{d-eq:test} with
$D$ replaced by $A_N(r,p)$ at $q_0$, or the simpler condition
\[
 k_0 A_N(r,p)<p-N-1 .
\]
In fact, in Section~\ref{short} a nonconstant $R^k$ has degree at most $kD$
and cannot take one prescribed value more often than this. The same
nonmonomial argument applies since $D<p$. We try
$1\le N\le\min(35,p-2)$ using integer powers to test each inequality.

The program \texttt{range\_check.py} first uses $r\le7$ for $p>100$
and obtains $7\,869$ certificates for both cases. For the remaining
$1\,721$ primes it computes $I$ by inverting $(\exp X-1)/X$ over
$\F_p$ through degree $p-3$. There are $1\,029$ regular primes.
For them Lemma~\ref{d-lem:family} excludes Case~II. The proof of Proposition~\ref{d-prop:first} excludes Case~I even
for $p=5,7$, since $c_1=-w/(1-w)$ and
$c_3=-w(1+w)/(6(1-w)^3)$ are both nonzero, contradicting rank at
most one for the odd logarithms.

For the $692$ irregular primes still under consideration the first-case
test of Proposition~\ref{d-prop:first} always succeeds. With $r=\iota$
the degree test handles $603$ and the gcd test $74$ more, counting
the first successful test in the loop.

The last $15$ pairs $(p,q)$ are as follows. Here $q$ need not be
the least split prime.
\begin{center}\small
\begin{tabular}{@{}rr@{\qquad}rr@{\qquad}rr@{}}
\toprule
$p$ & $q$ & $p$ & $q$ & $p$ & $q$\\
\midrule
37&149 &389&14783 &647&9059\\
59&827 &547&5471 &691&6911\\
157&1571 &587&8219 &1217&31643\\
353&4943 &617&4937 &1997&87869\\
379&10613 &631&6311 &3833&329639\\
\bottomrule
\end{tabular}
\end{center}
For these pairs, \texttt{combined\_check.py} checks $\D=\varnothing$
and evaluates the coefficients at all indices in
$I\cup\{2,4,\ldots,24\}$. In every row the coefficients on $I$ are
nonzero and at least thirteen coefficients in total are nonzero.
Here $1\le\iota\le3$. The character matrix on $I$ has full column
rank as above. Thus $s_q=\iota$ and $b_q>s_q^2$, so
Proposition~\ref{initial-empty} applies. The separate tests of
\texttt{range\_check.py} also check the criteria of
\cite[Theorem~7]{K95} for these witnesses.

Finally, at $p=3$ a unit at $\la$ is $\pm1$ modulo $\la$ and hence
its cube is $\pm1$ modulo $\la^3$. A sum of three such signs cannot
vanish modulo $\la^3$ since $\vp(3)=2$. This excludes Case~I.
The argument of Lemma~\ref{d-lem:family} works unchanged for $p=3$ with $j=2$,
and $\Z[\zeta_3]$ is Euclidean, so $r=0$ and Case~II is excluded.
\end{proof}
Theorems~\ref{d-th:range} and~\ref{rankmain} together with
\cite{HHO} prove Theorem~\ref{range}. The overlap starts at $10^8$.

\lead{An explicit target for an extension without GRH}
It would suffice to verify that for each irregular pair $(p,i)$ with
$163\,577\,356\le p<2^{31}$ some split prime $q\le 2^{53}$ detects
$C_i$. Different indices may use different primes. Indeed the
combined evaluation map is injective by the same character argument.
The following table gives two endpoint checks of \eqref{d-eq:small}
with $Q=2^{53}$. The first row stops just before the next row begins.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Lower endpoint $P$ & Rank cap $R$ & $N$ & $\lceil A_N(R,P)\rceil$ & $J_N$\\
\midrule
$163\,577\,356$&7&36&8065&1062\\
$381\,348\,997$&9&46&15468&1731\\
\bottomrule
\end{tabular}
\end{center}
The rank caps follow from \cite[pp.~1--3]{HHO}. Both ratios in
\eqref{d-eq:small} increase for fixed $Q,R,N$ in each row, and Case~I
is automatic. This is a conditional extension only. Section~7 of
\cite{HHO} reports the unit tests but does not specify this upper
bound for their primes.

\subsection{A sufficient numerical constant for all odd primes}\label{const}
The finite theorem, the depth estimate and Kolyvagin's first-case
bound give the following explicit target. The uniform inequality
\eqref{a-eq:abc} has an unspecified constant. We do not establish the
additional numerical hypothesis.

\begin{corollary}\label{target}
If \eqref{a-eq:abc} holds for all $K_p$ with $p\ge163\,577\,356$ at
$u=1/10$ with $C_{1/10}\le 2.5\cdot10^{13}$, then $F_p(K_p)$ has
only trivial points for every odd prime $p$.
\end{corollary}
\begin{proof}
By Theorem~\ref{d-th:range} it suffices to consider
$p\ge163\,577\,356$. Lemma~\ref{a-lem:upper} gives
\[
 C_{1/10}\ge f(p)h(P),\qquad
 f(s)=\frac{s-6}{s^{1/10}(1+\log s)} .
\]
The function is increasing for $s\ge10^8$ by logarithmic differentiation.
In Case~II, \eqref{basic} gives
$C_{1/10}\ge f(10^8)(10^8\log(10^8)-\log 2)>10^{15}$,
using $18<\log(10^8)<19$ and $(10^8)^{1/10}<7$.
In Case~I, \cite[Theorem~4]{K99} gives $p>7568\cdot10^{14}$.
Set $P_*=7\cdot10^{17}$. By Lemma~\ref{a-lem:lower},
\[
 C_{1/10}\ \ge\ \tfrac14\log(3/2) f(P_*)
 >\frac{P_*-6}{10\cdot61\cdot43}>2.5\cdot10^{13},
\]
since $\log(3/2)>0.4$, $P_*^{1/10}<61$ and $\log P_*<42$.
\end{proof}

\lead{Remaining question}
A bound on the ranks of the actual quotient classes, or enough
small primes meeting the tests in Theorem~\ref{s-successive},
would bypass a numerical $abc$ constant for Case~II. The fixed-field
density statements of Appendix~\ref{largeq} give no such bound.
The starting point in Theorem~\ref{a-th:large} is not effective here.

\appendix

\section{Sharp and finite refinements of the coefficient bound}\label{q-sec:two}
\subsection{Two characters}
\begin{proof}[Proof of Theorem~\ref{q-th:result}\textup{(ii)}]
It remains to rule out a nonzero triple with $s=2$, $b=3$. If
$\ph\not\equiv0$, then $\eta$ in Section~\ref{q-rank} is a nonzero indicator with
$a^m\eta\in\V_V$. Its constant Fourier coefficient is nonzero since
$1\le|\operatorname{supp}\eta|\le p-1$. If $\eta=1$, then $B\subset V$,
which is impossible. Otherwise $\eta=c+e a^u$ with $e\ne0$ and $u$
of order two, since $\eta$ takes only two values. On the coset
$\eta=1$ the two characters in $V$ are proportional. The restrictions
of $a^i$ for $i\in B$ belong to their span by the equations for
$g_i$, yet have rank at least $3/2$ by averaging. This is impossible.

Let $\ph=0$. The estimates of Section~\ref{q-count} with $b=3$ require $d=L=2$,
$R=0$, $\Delta=3$. If the largest even integers $\le n_1,n_2$ are
distinct they give $\Delta\le2$ by triangularity. Hence $n_1=D$ is
odd and $n_2=D-1$ even. All $a\in G$ give nonzero rows since $d=s$,
and they all have degree $D$ by \eqref{q-eq:row}. Each fibre has rank
at most one, since otherwise $W$ would contain only polynomials odd
about that centre modulo constants, contrary to $n_2$ being even.
By Lemmas~\ref{q-lem:rank} and~\ref{q-lem:det} there are exactly three
centres. Proportional rows have the same centre since their top two
coefficients determine it, with $3\le D<p$.

Write $V=\{v,v+u\}$. Since the column space is $\V_V$, two rows are
proportional exactly when the values of $a^u$ agree. Thus $u$ has
order three. For $x^u=1$, $P_{xa}=x^vP_a$, and recovery on the common
fibre gives $x^i=x^v$ for every $i\in B$. Hence $B=v+\langle u\rangle$
in $\Z/N$. Its exponents are spaced by $N/3\ge4$ since $p\ge11$
and $3\mid N$.

Take one representative $a_i$ of each fibre, $1\le i\le3$, and put
$t_i=T(a_i)$, $c_i=a_i^{u-v}$. Then $\sum_i c_iP_{a_i}=0$ since
$\sum_i a_i^u=\sum_i a_i^{2u}=0$. Also $w_i=c_i a_i^m$ is a cube root
of unity for every $i$. If $f\equiv0$, the top three coefficients
give $\sum_i w_i t_i^j=0$ for $j=1,2,3$ by the spacing of $B$.
The $t_i$ are distinct and nonzero, contradicting the Vandermonde
determinant.

Otherwise $D=p-2$ and every $f(a_i)$ is nonzero. Write
$F_r=-\sum_i c_i f(a_i)t_i^r$ and $U_r=\gamma_m\sum_i w_it_i^r$.
We have $F_0=F_1=0$ and $F_2\ne0$ by Vandermonde. Hence $m=p-3$,
or the next coefficient would give $F_2=0$. For $2\le r\le5$ the
coefficients of $X^{p-2-r}$ give
\[
 F_r+\binom{r+1}2U_{r-1}=0,
\]
since $(-1)^{r-1}\binom{p-3}{r-1}=\binom{r+1}2$ and $m-2\notin B$.
For the elementary symmetric functions $e_j$ of the three $t_i$, both
sequences satisfy $x_{j+3}=e_1x_{j+2}-e_2x_{j+1}+e_3x_j$. Substitution gives
\[
 0=\frac{30}{F_2}(U_4-e_1U_3+e_2U_2-e_3U_1)
 =e_1^3-4e_1e_2+8e_3=\prod_i(2t_i-e_1).
\]
Relabel so $t_3=e_1/2=t_1+t_2$. Then $U_2=(e_1/2)U_1$ gives
$0=-\gamma_m t_1t_2(w_1+w_2)$, impossible for two cube roots of unity
in odd characteristic. Sharpness is exhibited in Section~\ref{q-sec:example}.
\end{proof}
\subsection{A triangular bound in small dimensions}\label{q-sec:small}
Assume $3\le s\le11$ and $b>\tri(s)$. Necessarily
$p\ge s(s+1)+5$ since $b\le(p-3)/2$. By Section~\ref{q-rank} we may assume
$\ph=0$. We give a second way of selecting the minor of Lemma~\ref{q-lem:det}.

\lead{Finite integer test}
Start a list of deficits with $t_1=0$ and $u_1=1$. At length $i-1$,
branch over all integers $t_{i-1}<t_i\le u_{i-1}$. For each extended
list set $u_i$ equal to the first odd $u\ge2i-1$ for which the
maximal minors of the integer matrix
\[
 \left(\binom{x}{t_j}\right)_{x=1,3,\ldots,u\,;\ j=1,\ldots,i}
\]
have a positive gcd with all prime factors $<i(i+1)+5$.
Here gcd one is allowed. Thus the matrix has rank $i$ in the field
under consideration. The following are the counts and maxima over
all lists at each depth. The last row records $\sum_{j\le i}(u_j-t_j)$.
\begin{center}\small
\setlength{\tabcolsep}{4.6pt}
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$i$ &1&2&3&4&5&6&7&8&9&10&11\\
\midrule
Lists &1&1&2&5&14&42&146&602&2195&8747&34642\\
Max.\ $u_i$ &1&3&5&7&9&13&15&19&23&25&27\\
Max.\ sum &1&3&6&10&15&21&28&36&45&55&66\\
\bottomrule
\end{tabular}
\end{center}
For $i\le5$ the initial square determinants, in lexicographic order, are
\[
\begin{gathered}
 1\quad|\quad 2\quad|\quad 8,16\quad|\quad64,160,144,240,272,\\
 1024,3072,3584,2048,5376,8064,4992,5376,4224,7168,11648,7424,9856,7936 .
\end{gathered}
\]
These suffice through $s=5$. For $6\le s\le11$ the finite enumeration
is reproduced in \texttt{quadratic/verify.py}. The extra rows matter. For
$t=(0,1,3,5,7,9)$ the first determinant is $353792=512\cdot691$,
whereas replacing $11$ by $13$ gives $5227520$, prime to $691$.

\lead{Proof of Theorem~\ref{q-th:result}\textup{(iii)}}
Read the decreasing degrees of $W$ in blocks. If the next degree $D$
is even use row $D$ for this singleton. If $D$ is odd start a list with
$t_1=0$. At stage $i$ the degrees in this block are $D-t_j$, $j\le i$.
If $D\le u_i$, discard this block and all lower degrees, setting $R=D$.
Otherwise, if the next deficit is $\le u_i$ extend the list. If it is
larger or there are no more degrees, close the block.

For a closed odd block the leading binomial matrix at even orders
$D-x$ has entries $\binom{D-t_j}{D-x}=\binom{x}{t_j}\binom D x/\binom D{t_j}$.
These scalings are units. In increasing $x$, select independent rows
greedily. The $j$th selected $x$ is $\le u_j$ by the prefix rank test.
Thus the block costs at most $\tri(i)$ in $\Delta$. All selected
orders exceed every later degree, so the full minor is block triangular.

Set $R=0$ if nothing was discarded. With $L$ retained degrees,
$\Delta\le\tri(L)$ by superadditivity. If degrees were discarded,
$\lfloor(R+1)/2\rfloor\le\tri(d-L)$ by the row of maxima for $u_i$.
Lemma~\ref{q-lem:det} now yields
$b\le\tri(d-L)+(s/d)\tri(L)\le(s/d)\tri(d)\le\tri(s)$, as needed. \hfill$\square$
\subsection{Examples and the exact density for two characters}\label{q-sec:example}
\lead{Examples}
For $p=11$, $q=23$ and $t=4$ the coefficients in increasing even
order are $(0,5,10,2)$. Thus $b=3$ suffices for every two-element $V$.
For $q=353$ and $t=58$ they are $(3,0,0,4)$. Take $V=B_q=\{2,8\}$,
$\ph=f=0$, $\alpha(a)=-a$. Every $g_j$ is a linear combination of
$a^2$ and $a^8$. This is a genuine nonzero local triple at $b=2$.

For $p=37$, $q=2591$, $t=234$ one has $B_q=\{2,4,\ldots,32\}$.
Both $V=\{28,30,32\}$ and $V=\{24,26,28,30,32\}$ pass our size test.
For either choice $S=V-32$ contains $0,-2$, so $S\cap(S+S)$ contains
$0$ and its translate by $-2$ meets $S$. Thus both alternatives of
the shift test in \eqref{c-eq:shift} fail. Here $I=\{32\}$. The larger
sets distinguish local tests and do not give a newly settled exponent.
In the remainder of this appendix write $B=B_q$. Recall that
$\Omega_q(V)$ denotes $\Omega(V)$ with the residue coefficients at $q$.
When $I\subseteq B_q$ and $|I|=2$, the size test determines vanishing
exactly. More generally, for \emph{any} two-element $V\subseteq B$,
\begin{equation}\label{q-eq:iff}
 \Omega(V)=\{(0,0,0)\}\quad\Longleftrightarrow\quad B\ne V .
\end{equation}
Indeed Theorem~\ref{q-th:result}(ii) applies if $b>2$. When $B=V$,
the triple $\ph=f=0$, $\alpha(a)=-a$ again works by \eqref{q-eq:system}.
The latter construction works for any $B\subseteq V$.

\begin{corollary}\label{q-cor:density}
Suppose $|I|=2$ and Vandiver's conjecture holds at $p$. Put
$m_0=(p-3)/2$. Among primes $q\equiv1\bmod p$ the relative natural
density of those satisfying $I\subseteq B_q$ and $\Omega_q(I)=0$ is
\[
 \left(1-\frac1p\right)^2\left(1-p^{-(m_0-2)}\right).
\]
Conditionally on $I\subseteq B_q$, the relative proportion failing
the local system test is exactly $p^{-(m_0-2)}$.
\end{corollary}
\begin{proof}
Use the Kummer group and the Chebotarev count in
\cite[Section~3.2, pp.~58--61]{Sw}. Under the stated hypothesis
the group over $\Q(\zeta_p)$ has $m_0$ independent coordinates of
order $p$, one for each even index. Conjugation preserves the support.
For any prescribed set $J$ of even indices, the Frobenius elements
with support exactly $J$ number $(p-1)^{|J|}$. Thus the relative density
of $B_q=J$ among split primes is $(p-1)^{|J|}/p^{m_0}$. The probability
of containing $I$ is $(1-1/p)^2$. By \eqref{q-eq:iff} we subtract only
the density $(p-1)^2/p^{m_0}$ of the exact support $I$.
\end{proof}

\lead{Strict comparison at an actual irregular support}
For $p=157$, direct Bernoulli recurrence gives $I=\{62,110\}$.
The prime $q=128113$ and $t=57248$ give $\gamma_{62}=66$ and
$\gamma_{110}=76$. These two nonvanishings imply Vandiver at $157$
by \cite[Proposition~3.1.1]{Sw}. Thus $m_0=77$, and the split primes
with $B_q=\{2,62,110\}$ have positive relative density $156^3/157^{77}$.
For each such prime our test forces $\Omega_q(I)=0$. The criterion
$b\ge16$ fails, as does the separate shift alternative in Appendix~\ref{moments}
since $0\in I-110$ and $\gamma_{108}=0$. Conversely $B_q=I$ occurs
with relative density $156^2/157^{77}$ and always admits a nonzero
triple. These are statements about the local system alone. They
give no simultaneous density assertion for $\mathcal D=\varnothing$
or for the moment conditions in Appendix~\ref{moments}.

\section{Moments and ordered auxiliary primes}\label{moments}
Throughout this appendix $p\ge11$. For the criteria using $I$
assume $I\ne\varnothing$. We describe a second way to
supply the initial reduction. Its tests use the values on the finite
set $\D$. Here $\Omega_q$ denotes $\Omega$ with the coefficients at $q$.
The variable $r\in\D$ denotes a residue,
and $S$ used in a sumset denotes a set of exponents.
Indices are taken in $\Gamma=\Z/(p-1)$. For $A\subset\Gamma$, $A+b$ denotes a
translate and $[j]A$ a $j$-fold sumset, with repetitions allowed.
Choose a prime $q=kp+1$, $t\in\F_q^\times$ of order $p$, and let
$t^{\ell(u)}=u^k$ define $\ell(u)\in\F_p$ for $u\in\F_q^\times$. Set
\[
 H=(\F_q^\times)^p,\qquad \D=H\cap(1-H),\qquad
 \gamma_i=-\sum_{h=1}^{p-1}h^{-i}\ell(1-t^h),\quad 1\le i\le p-2 .
\]
Write $B_q=\{i:2\le i\le p-3,\ i\text{ even},\ \gamma_i\ne0\}$ and $c=\gamma_{p-3}$.
For $r\in\D$ choose any $w\in\F_q$ with $w^p=r$ and put
\begin{equation}\label{c-eq:mu}
 \mu_b(r)=\sum_{h\in\F_p}h^b\ell(1-wt^h),\quad b\ge1,\qquad
 \mu_0(r)=\ell(1-r)=0 .
\end{equation}
Only use $\mu_b$ when all lower moments vanish. At that point it
is independent of the lift, since replacing $w$ by $wt^d$ replaces
the weight $h^b$ by $(h-d)^b$. In particular $M=\mu_1$ is always defined
and $N=\mu_2$ is defined on $\D_0=\{r\in\D:M(r)=0\}$.

\begin{theorem}[Two moments]\label{c-th:two}
Suppose $I\subseteq B_q$ and $|B_q|\ge \Threshold(|I|)$.
Let $e$ count the distinct nonzero values of $M^2$. Assume
\begin{enumerate}[label=\textup{(\roman*)}]
\item $0\notin[2j](I+1)$ for $1\le j\le e$.
\item If $\D_0\ne\varnothing$, then $c+N(r)\ne0$ for all $r\in\D_0$.
With $Z=(\{c\}\cup\{c+N(r):r\in\D_0\})\setminus\{0\}$ require also
$0\notin[j](I+2)$ for $1\le j\le |Z|$ in this case.
\end{enumerate}
Then Case~II is impossible over $K$.
\end{theorem}

For $\D=\varnothing$ this recovers Sweeney's Theorem~2, with a smaller sufficient threshold when $|I|>1$. In his notation our
$p,q$ are $\ell,p$ and the condition $q\in J(p)$ is $\D=\varnothing$
\cite[pp.~7--10]{Sw}. In particular, when $6\mid k$, a primitive sixth
root and its inverse belong to $\D$, so his Theorem~2 cannot be applied
at this $q$. Theorem~\ref{c-th:two} allows these roots and also allows $c=0$.
When $c=0$, a zero or pole of the reduction is invisible to the second
moment. We keep these two boundary cases for Sweeney's equations.
\subsection{An ordered criterion}
For $A\subseteq\Gamma$ put
$\V_A=\Span_{\F_p}\{a\mapsto a^i:i\in A\}$ on $\F_p^\times$.
Products of functions have support in the sumset and intersections
of these spaces correspond to intersections of supports.

\begin{lemma}[Vanishing by power sums]\label{c-lem:trace}
Suppose $g\in\V_A$ and all its nonzero values belong to $Z\subseteq\F_p^\times$.
If a polynomial
\begin{equation}\label{c-eq:selector}
 P(X)=\sum_{\substack{1\le j\le p-1\\0\notin[j]A}} b_j X^j
 \quad\text{satisfies}\quad P(z)=1\quad(z\in Z),
\end{equation}
then $g=0$. In particular it suffices that the first $|Z|$ powers
are allowed, since one can use $1-\prod_{z\in Z}(1-X/z)$.
\end{lemma}
\begin{proof}
Each allowed $g^j$ has zero sum over $\F_p^\times$ by character
orthogonality. Thus $\sum_a P(g(a))=0$ in $\F_p$, and this sum counts
at most $p-1$ nonzero entries. The count must be zero.
\end{proof}

\lead{The local tests at a given support}
Let $\varnothing\ne V\subseteq\Gamma$ and $B_q\ne\varnothing$.
Put $m=\max B_q$ and $\delta=p-1-m$. The set $V$ need not be
contained in $B_q$.
At a given $q$ impose the following two tests.

\begin{enumerate}[label=\textup{(\alph*)}]
\item Start with $R=\D$. For $b=1,\ldots,\delta$, stopping once $R$ is
empty, set
\[
 c_b=\gamma_{p-1-b},\qquad Y_b(r)=\mu_b(r)+c_b,\qquad
 Z_b=\bigl(\{c_b\}\cup\{Y_b(r):r\in R\}\bigr)\setminus\{0\}.
\]
At $b=1$ require \eqref{c-eq:selector} for $A=[2](V+1)$ and
$Z=\{z^2:z\in Z_1\}$. At $b\ge2$ require it for $A=V+b$ and
$Z=Z_b$. Retain in $R$ only those $r$ for which $Y_b(r)=0$.
Require $R$ to be empty at the end. We will see that $c_b=0$ for
$b<\delta$, so all the moments used here are well defined.
\item Require $|B_q|\ge \Threshold(|V|)$, or use the following alternative.
Put $S=V-m$ and $\C=S\cap(S+S)$. The alternative requires $m\ge4$ and
\begin{equation}\label{c-eq:shift}
 \C=\varnothing\quad\text{or}\quad
 \left(m\ge6,\ \gamma_{m-2}\ne0,\ 
 (\C-2)\cap\bigl(S\cup(S+S)\bigr)=\varnothing\right).
\end{equation}
\end{enumerate}

\begin{theorem}[Ordered auxiliary primes]\label{c-th:main}
Take a list $q_1,\ldots,q_s$ of auxiliary primes. Starting with $I_0=I$ set
\[
 V_j=I_{j-1}\cap B_{q_j},\qquad I_j=I_{j-1}\setminus V_j .
\]
If all $V_j$ are nonempty, $I_s=\varnothing$, and $q_j$ passes both
local tests with support $V_j$ for every $j$, then Case~II is impossible.
\end{theorem}

With a single prime, the first two steps of (a) and the cardinality
option in (b) give Theorem~\ref{c-th:two} by Lemma~\ref{c-lem:trace}.
When $c\ne0$, $m=p-3$ and $V-m=V+2$ in $\Gamma$. Thus \eqref{c-eq:shift}
uses only the two highest even coefficients and their translates.
The ordering in Theorem~\ref{c-th:main} matters because the moment
conditions are tested on the remaining support at each step.
\subsection{Detection and the row formula}
In the next lemma write $\ell_{q,a}=L_a$ and $\Pi=\U$. We retain
the letter $V$ for a set of exponents locally.
\begin{lemma}[Detection by individual characters]\label{c-lem:detect}
Suppose $\bigcup_j B_{q_j}\supseteq I$. Then
$\Pi=\bigoplus_{i\in I}\Pi^{(i)}$ with each summand one-dimensional.
If a class $[b]\in\Pi$ is supported on $U\subseteq I$, its local
logarithm $a\mapsto\ell_{q,a}(b)$ belongs to $\V_{U\cap B_q}$.
If this function vanishes, all components of $[b]$ in $U\cap B_q$ vanish.
\end{lemma}
\begin{proof}
For each $i\in I$ the hypothesis supplies some prime with
$\gamma_i\ne0$. We use the classical input in \cite[Russian edition,
p.~168, after Theorem~3]{K95}, with the detailed proof and character
description in \cite[Proposition~3.1.1 and Appendix~B]{Sw}. It gives
$A^+=0$ for $A=\Cl(K)/p\Cl(K)$. The unramified Kummer pairing
$A\times\Pi\to\mu_p$ pairs $A^{(1-i)}$ with $\Pi^{(i)}$.
The even part of $\Pi$ is generated by the classes of the cyclotomic
units $C_i$ for $i\in I$, one per character, and the odd part is zero.
This input does not require the residue curve to have only trivial points.

More explicitly the idempotent for $i$ is
$-\sum_{h\ne0}h^{-i}\sigma_h$ over $\F_p$. The component of $1-\zeta$
under this idempotent has logarithm $\gamma_i$ at $\mathfrak q_1$.
For a primitive root $g\bmod p$ the real cyclotomic unit obtained from
$(1-\zeta^g)/(1-\zeta)$ by a root of unity has $i$-component equal
to $g^i-1$ times that component in $K^\times/K^{\times p}$.
The root of unity contributes nothing to an even nontrivial component.
This is the generator of \cite[p.~8]{Sw} up to inversion, and
$g^i-1\ne0$. Thus the logarithm of the generator vanishes exactly
when $\gamma_i=0$. Since $\ell_{q,a}(b)=\ell_{q,1}(\sigma_a b)$,
the assertion follows from independence of the characters $a^i$.
\end{proof}

\begin{theorem}[Moment tests on successive kernels]\label{c-actual}
Start with $D_0=\U$ and a finite list $q_1,\ldots,q_s$ of split
rational primes. At step $j$ let $V_j$ consist of the exponents
on which $L_\fq$ is nonzero on $D_{j-1}$ for $\fq\mid q_j$ and put
\[
 D_j=K_{q_j}(D_{j-1}).
\]
Suppose $D_s=0$ and at each step $V_j$ and $B_{q_j}$ are nonempty and
both tests \textup{(a)} and \textup{(b)} hold with $V=V_j$.
Then Case~II is impossible.
\end{theorem}

Here $D_j$ is a subspace of the Kummer radical. A component of
dimension greater than one still occurs in $D_j$ after being
detected at $q_j$. The theorem uses no assumption on multiplicities,
Vandiver or the size of the auxiliary primes. We prove it first
and then specialize to Theorem~\ref{c-th:main}.

\subsection{From the residue curve to the equations}
Fix a normalized $u$ in \eqref{d-eq:family} and one $q$. Suppose
$a\mapsto b_j(a)=L_a(U_j)$ belongs to $\V_V$ for every $j\in G$.
This is automatic if all $[U_j]$ lie in a stable subspace whose
detected exponents are contained in $V$, by \eqref{d-eq:equiv}.
Use $L$ as in \eqref{c-eq:L}. In particular $c_b=0$ for $b<\delta$.

\lead{The local rows}
At $\mathfrak q_a$ let $w$ be the reduction of $u$, allowing infinity,
and write $h=aj$. We have $b_j(a)=L_a(W_j)-L_a(W_1)$.
Write $\equiv_j$ for equality up to an additive constant independent
of $j$. For $w=0$ or $\infty$, respectively, we have
\[
 b_j(a)\equiv_j-L(h)\qquad\text{or}\qquad
 b_j(a)\equiv_j-L(h)+kh.
\]
At a pole the stripped logarithm of $-u$ cancels.
For $w=t^{-s}$ put $F_0(a)=L_a(1-u^p)$ if $s\ne0$ and $F_0(a)=0$ if $s=0$.
Then
\begin{equation}\label{c-eq:row}
 b_j(a)\equiv_j L(h-s)-L(h)+F_0(a)\mathbf1_{h=s}.
\end{equation}
Indeed, when $s\ne0$, the product of the nonsingular factors of
$1-u^p$ reduces to $p$. Thus at $h=s$ the stripped singular factor
contributes $F_0(a)-\ell(p)$. When $s=0$ all $W_j$ reduce to one.
For every other $w$ we have $b_j(a)\equiv_j\ell(1-wt^h)-L(h)$.

\begin{lemma}[Initial reductions]\label{c-lem:mom}
At the initial solution $1-u^p=v^p$, test \textup{(a)} forces all the
reductions $w$ to lie in $\{0,\infty\}\cup\mu_p$.
\end{lemma}
\begin{proof}
Initially $F_0=0$. For $1\le b\le\delta$ form
\[
 R_b(a)=a^b\sum_{j\ne0}j^b b_j(a)\in\V_{V+b}.
\]
Terms constant in $j$ vanish in this sum. If $w=0,\infty$ its value
is $c_b$ since $b+1\le p-2$. For $w\in\mu_p$ the degree of
$L(h-s)-L(h)$ is at most $m-1$, and $b+m-1\le p-2$.
The sum is then zero. In every other case $r=w^p\in\D$ by the
original equation, and $R_b(a)=\mu_b(r)+c_b$ at any step reached
by this residue. For $b=1$ apply Lemma~\ref{c-lem:trace} to $R_1^2$.
For later steps apply it to $R_b$ itself. Each time the function
vanishes, leaving only the stated list of possible interior
residues. As $c_b=0$ before the last step, every subsequent moment
used is independent of the lift. No interior residue survives.
\end{proof}

\lead{The change of variables}
For $a$ fixed, regard $j\mapsto b_j(a)$ as the unique polynomial on
$\F_p^\times$ of degree at most $p-2$. Let $g_r(a)=[j^r]b_j(a)$, so
$g_r\in\V_V$ by linearity. If $w=0$ put $\varphi=1$ and if $w=\infty$
put $\varphi=-1$, in both cases setting $s=F_0=0$.
For $w=t^{-s}$ put $\varphi=0$. In all cases define
\begin{equation}\label{c-eq:dictionary}
 \beta(a)=a,\qquad \alpha(a)=-s,\qquad T(a)=s/a,\qquad
 f(a)=T(a)F_0(a).
\end{equation}

\begin{lemma}[The coefficient identity]\label{c-lem:bridge}
Suppose either that this is the initial step after Lemma~\ref{c-lem:mom},
or that every $w$ lies in $\mu_p$. Then $g_{p-2}=-f$, and for $1\le r\le p-3$
\begin{equation}\label{c-eq:g}
 g_r=-\gamma_r\varphi^r\beta^r+
 \sum_{\substack{i\in B_q\\i>r}}\binom{i}{r}\gamma_i
          \alpha^{i-r}\beta^r
 +(-1)^r\alpha^{p-2-r}\beta^{r+1}f .
\end{equation}
Consequently $(\varphi,\alpha,f)\in\Omega_q(V)$ as defined by
Sweeney \cite[pp.~11--12, (2.1.1)]{Sw}.
\end{lemma}
\begin{proof}
On the boundary the first term gives all positive coefficients,
including $r=1$ because $\gamma_1=k/2$. For $w=t^{-s}$ expand
$L(aj-s)-L(aj)$ using \eqref{c-eq:L}. The linear difference is
constant and the positive coefficients are the middle sum.
If $s\ne0$, the indicator of $j=T$ on $\F_p^\times$ has polynomial
$-\sum_{r=0}^{p-2}j^r T^{-r}$. Thus its contribution at $r=p-2$
is $-TF_0=-f$. At $1\le r\le p-3$ the contribution is
\[
 -F_0 T^{-r}=-T^{p-2-r}f=(-1)^r\alpha^{p-2-r}\beta^{r+1}f.
\]
For $s=0$ the entire row vanishes.

In particular $f=-g_{p-2}\in\V_V$, which is an essential support
condition on the rescaled logarithm. The range of $\varphi$ is
contained in $\{0,1,-1\}$, $\varphi\ne0$ implies $\alpha=0$
pointwise, and $\alpha=0$ implies $f=0$. Finally either
$f\equiv0$ in the initial step or $\varphi\equiv0$ at all later
steps covered by the lemma. This last disjunction holds for whole
functions, as required in the definition of $\Omega_q(V)$.
\end{proof}
\subsection{A second sufficient test via translates}
\begin{proposition}\label{c-prop:rigid}
Test \textup{(b)} implies $\Omega_q(V)=\{(0,0,0)\}$.
\end{proposition}
\begin{proof}
The cardinality option follows from Theorem~\ref{q-th:result}.
The other option uses individual coefficients.
Take any triple in $\Omega_q(V)$, define $T=-\alpha/\beta$, use
\eqref{c-eq:g} for $1\le r\le p-3$, and extend by $g_{p-2}=-f$.
If $\varphi$ is not identically zero, then $f\equiv0$. Put
$E=\varphi^2$. Since $m$ is the highest nonzero even index,
\[
 a^{-m}g_m=-\gamma_m E,\qquad
 E a^{-m}g_{m-2}=-\gamma_{m-2}a^{-2}E .
\]
The first identity and $E^2=E$ give $E\in\V_\C$.
In the second alternative of \eqref{c-eq:shift}, $a^{-2}E$ also
belongs to $\V_{S+S}$. Either alternative forces $E=0$, a
contradiction. We have proved $\varphi\equiv0$.

Put $(X,Y,Z,W)=a^{-m}(g_{m+1},g_m,g_{m-1},g_{m-2})$,
and let $A_j=(-1)^j\binom mj\gamma_m$. All four functions belong to
$\V_S$. In \eqref{c-eq:g} the last term is $-T^{p-2-r}f$.
Consequently
\begin{equation}\label{c-eq:high}
 Y=XT,\qquad Z=(A_1+Y)T,\qquad W=(A_2+Y)T^2 .
\end{equation}
These imply
\begin{align}
 XZ-Y^2 &= A_1Y, \label{c-eq:zy}\\
 Z^2-YW &=(A_1-A_2)^2 T^2+(2A_1-A_2)W . \label{c-eq:zw}
\end{align}
Here $A_1,A_2,A_1-A_2$ are nonzero, the last being
$-m(m+1)\gamma_m/2$. Hence $Y\in\V_\C$ and
$T^2\in\V_{S\cup(S+S)}$.

When $\C\ne\varnothing$, the second alternative in \eqref{c-eq:shift}
applies. Define $U=a^{-m}g_{m-3}$, $V'=a^{-m}g_{m-4}$ and
$D_j^*=(-1)^j\binom{m-2}{j}\gamma_{m-2}$. Then
\[
 U=(A_3+Y)T^3+D_1^*a^{-2}T,\qquad
 V'=(A_4+Y)T^4+D_2^*a^{-2}T^2 .
\]
In particular
\[
 XU-YW=(A_3-A_2)(W-A_2T^2)+D_1^*a^{-2}Y.
\]
Since $D_1^*\ne0$, $a^{-2}Y\in\V_{S\cup(S+S)}$, forcing $Y=0$.
If $\C$ is empty we already have $Y=0$ by \eqref{c-eq:zy}.

Now $T=Z/A_1\in\V_S$ and $T^2=W/A_2\in\V_\C$.
For nonempty $\C$, the formula for $V'$ and $T^4\in\V_{S+S}$ give
$a^{-2}T^2\in\V_{S\cup(S+S)}$ as $D_2^*\ne0$. Thus in either case
$T^2=0$. It follows that $\alpha=0$, whence $f=0$ by the defining
conditions.
\end{proof}
\subsection{Completion of the descent}\label{c-sec:descent}
\begin{proof}[Proof of Theorem~\ref{c-actual}]
Start at a normalized solution. At each subsequent step of descent
we will have $u^p\equiv1$ above every $q_j$. Fix the current $u$,
and process all the primes in order, without changing $u$.

Lemma~\ref{d-lem:family} gives $[U_l]\in D_0$ for all $l\in G$.
If every $[U_l]$ lies in $D_{j-1}$, its row as a function of $a$
at $q_j$ lies in $\V_{V_j}$. At the initial solution
Lemma~\ref{c-lem:mom} removes the interior residues. In later
steps of descent all residues already lie in $\mu_p$.
Lemma~\ref{c-lem:bridge} and Proposition~\ref{c-prop:rigid}
now force $\varphi=\alpha=f=0$. Thus $u$ reduces to $1$ above
$q_j$. In particular every $U_l$ reduces to one there, and
$[U_l]\in D_j$ by definition of the kernel.

After the last prime $[U_l]\in D_s=0$ for all $l$. Take a $p$th
root of $U_2$ as in Lemma~\ref{d-lem:family}. Its $p$th power is
one modulo every prime above the chosen list, even after normalization.
Start the list again at $D_0$. The positive integer $n$ decreases by
one at each step of descent, contradicting \eqref{d-eq:depth}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c-th:main}]
The condition $I_s=\varnothing$ implies $\bigcup_j B_{q_j}\supseteq I$.
By Lemma~\ref{c-lem:detect}, $D_0$ is the direct sum of the lines
of characters in $I$. If $D_{j-1}$ is the sum for $I_{j-1}$,
its detected exponents are exactly $I_{j-1}\cap B_{q_j}$, and
$D_j$ is the sum for $I_j$. Thus Theorem~\ref{c-actual} applies.
\end{proof}
\begin{corollary}\label{q-cor:global}
If $\D=\varnothing$, $I\subseteq B_q$ and $b_q\ge\Threshold(|I|)$,
then Case~II is impossible.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{c-th:main} with one prime. Test (a) has no
interior values to remove.
\end{proof}
\lead{A shorter check for a known exponent}
Use the irregular set $I=\{701898,2124676\}$ reported for
$p=2124679$ in \cite[p.~57, example~1]{Sw}. Take the same prime
$q=135979457=64p+1$, with $t=2^{64}\bmod q=60025853$.
The script \texttt{three\_logs.py} verifies primality, the order of $t$,
and $\mathcal D=\varnothing$ by enumerating the subgroup of order $64$.
It gives
\begin{center}\small
\begin{tabular}{@{}rrr@{}}
\toprule
$i$ & $\gamma_i$ & $t^{\gamma_i}\bmod q$\\
\midrule
701898 & 408348 & 30483533\\
2124676 & 813840 & 86112926\\
2124674 & 1175432 & 123074747\\
\bottomrule
\end{tabular}
\end{center}
These three entries suffice for Corollary~\ref{q-cor:global}. The original
test uses the irregular indices and sixteen designated even indices,
with one overlap. To check the published irregular set independently,
\texttt{check\_irregular.py} inverts
$\sum_{j=0}^{p-3}X^j/(j+1)!$ over $\F_p$ modulo $X^{p-2}$.
The inverse has coefficients $B_i/i!$. Multiplication checks the inverse,
and scanning all $1\,062\,338$ relevant even coefficients gives precisely
the two indices above. This shortens the local check of a known result.

\subsection{Symmetries of the moments}\label{m-sec:sym}
In this subsection assume $p\nmid k$. For every $r\in\D$ we can now
choose the unique $w\in H$ with $w^p=r$. Extend $N$ to all of
$\D$ using this choice, so that
\begin{equation}\label{m-eq:M}
 M(r)=\sum_{h=0}^{p-1}h\,\ell(1-wt^h),\qquad
 N(r)=\sum_{h=0}^{p-1}h^2\,\ell(1-wt^h).
\end{equation}
On $\D_0$ this is the same function as in the test.
The group generated by $r\mapsto r^{-1}$ and $r\mapsto 1-r$ preserves
$\D$, since $-1\in H$. One value of $M$ determines $M$ throughout an
orbit. This fact is related to the linear relations between cusps of the Fermat
curve due to Rohrlich \cite[Theorem~29]{BM}. We give a finite-field proof
that also determines the constant modulo $p$th powers.
\begin{lemma}\label{m-lem:sym}
If $r\in\D$, then $M(r^{-1})=M(1-r)=-M(r)$.
\end{lemma}
\begin{proof}
Use $w^{-1}$ and change $h$ to $-h$ for inversion. The extra terms vanish
because $\sum h=\sum h^2=0$ in $\F_p$.

For the other identity work on the smooth projective Fermat curve with
affine equation $X^p+Y^p=1$ over $\F_q$. Consider
\[
 P(X,Y)=\sum_{i=0}^{p-1}Y^{p-1-i}\prod_{h=0}^{i-1}(1-Xt^h).
\]
At $(t^{-b},0)$ for $0\le b<p$, $Y$ is a uniformizer and $1-Xt^b$
has order $p$. Thus $P$ has order $p-1-b$, from the term $i=b$.
To compute its order at $(0,t^b)$, put
\[
 v_i=Y^{-i}\prod_{h=0}^{i-1}(1-Xt^h),\qquad
 V_j=\sum_{i=0}^{p-1}t^{ij}v_i .
\]
As $v_p=v_0$, summing $Yv_{i+1}=(1-Xt^i)v_i$ gives
$XV_{j+1}=(1-Yt^{-j})V_j$.
For $0\le j<b$ the factor on the right is a unit at $(0,t^b)$.
Hence $P=Y^{p-1}V_0$ has order at least $b$ there.

These lower bounds sum to $p(p-1)$, the full intersection degree of the
homogenization of $P$ with the curve. Indeed $P(0,1)=p\ne0$.
All bounds are equalities and there are no further zeros, including at infinity.
Comparing homogeneous forms of degree $p(p-1)$ with the same zero divisor gives
\begin{equation}\label{m-eq:poly}
 P(X,Y)^p=C\prod_{b=0}^{p-1}(1-Xt^b)^{p-1-b}
                    \prod_{b=0}^{p-1}(1-Yt^{-b})^b
\end{equation}
for a constant $C\in\F_q^\times$. At $(0,1)$ this gives
$C=p^p/\prod_{b=1}^{p-1}(1-t^{-b})^b$. The logarithm of the denominator
is zero by pairing $b,-b$ and using $\sum b^2=0$.
Now take $X^p=r$, $Y^p=1-r$ in $\F_q$ and apply $\ell$ to
\eqref{m-eq:poly}. The two products give $-M(r)$ and $-M(1-r)$, respectively.
\end{proof}

\begin{lemma}\label{m-lem:N}
With the lifts in $H$ used in \eqref{m-eq:M},
\[
 N(r^{-1})=N(r),\qquad N(r)+N(1-r)+N\bigl(r/(r-1)\bigr)=-c.
\]
\end{lemma}
\begin{proof}
Inversion follows by changing $h$ to $-h$ and using $\sum h^2=\sum h^3=0$.
On the same curve, let $A_j=(0,t^j)$, $B_j=(t^{-j},0)$ and
$C_j=(-t^j:1:0)$. Fix any cusp $P_0$. We use the relations
of Rohrlich in V\'elu's indexing \cite[pp.~28-01 and 28-10]{Velu}.
In the Jacobian, each cusp difference is killed by $p$ and
\[
 \sum_j (A_j-P_0)=\sum_j(B_j-P_0)=\sum_j(C_j-P_0)=0,\qquad
 \sum_j j^2(A_j+B_j+C_j-3P_0)=0 .
\]
Indeed, in V\'elu's equation with three plus signs replace $Z$ by $-Z$.
The relations specialize at $\zeta\mapsto t$ by good reduction at $q$,
since these points extend to sections of the smooth projective model.

Consider the function
\[
 R(X,Y)=\prod_{h=1}^{p-1}\bigl((1-Xt^h)(1-Yt^h)(1+(X/Y)t^h)\bigr)^{h^2}.
\]
Write $J=\sum_{h=1}^{p-1}h^2\in p\Z$. The three factors vanish to order
$p$ at $B_h,A_{-h},C_{-h}$ respectively, and their poles are simple.
Thus
\[
 \tfrac1p\operatorname{div}R=\sum_h h^2(B_h+A_{-h}+C_{-h})
      -\tfrac Jp\left(2\sum_j C_j+\sum_j B_j\right).
\]
This divisor is principal by the displayed relations, since replacing
$h$ by $-h$ does not change its square modulo $p$. A defining function
can be taken over $\F_q$ by normalizing its value at $(0,1)$ to one,
which makes it Frobenius invariant. Thus $R/R(0,1)$ is a $p$th power.
Now $\ell(R(0,1))=\sum_h h^2\ell(1-t^h)=-c$. Evaluating with
$X,Y\in H$, $X^p=r$, $Y^p=1-r$, gives the formula because
$-X/Y\in H$ is the chosen lift of $r/(r-1)$.
\end{proof}
If $2\in H$, the orbit $\{-1,2,1/2\}$ has $M=0$ by Lemma~\ref{m-lem:sym}.
Using $(1+t^h)=(1-t^{2h})/(1-t^h)$ for $h\ne0$ gives
$N(-1)=3c/4$, so $N(2)=N(1/2)=-7c/8$ by Lemma~\ref{m-lem:N}.
The corresponding values $-c-N(r)$ are $-7c/4$ and $-c/8$,
both nonzero whenever $c\ne0$.
\subsection{Sixth roots and the last moment}
Some of the last moment values can be predicted directly. For $b>0$
and $w\ne0$, use the auxiliary sum
$P_b(w)=\sum_{h\ne0}h^b\ell(1-wt^h)$ whenever every factor is
nonzero. In particular $P_b(1)=-c_b$. This notation fixes a lift
even when lower moments have yet to vanish.

\begin{corollary}\label{c-cor:six}
Suppose $\D$ consists of the two primitive sixth roots. Test \textup{(a)}
holds without computing any moments if
\[
 6^\delta+3^\delta+2^\delta-1\not\equiv0\pmod p,\qquad
 0\notin[2](V+b)\quad
 \text{for every odd }1\le b<\delta\ \text{and for } b=\delta .
\]
\end{corollary}
\begin{proof}
Choose inverse lifts $w,w^{-1}$ of order six, possible since
$p$ is coprime to six. Changing $h$ to $-h$ gives
$P_b(w^{-1})=(-1)^b P_b(w)$ for $1\le b\le\delta$,
because the extra power sums of degrees $b$ and $b+1$ vanish.
For $e\mid6$, summing over $v^e=1$ and using
$\prod_{v^e=1}(1-vt^h)=1-t^{eh}$ gives
\[
 \sum_{v^e=1}P_b(v)=-e^{-b}c_b.
\]
By inclusion-exclusion, for even $b$,
\[
 P_b(w)=P_b(w^{-1})
       =-\tfrac12(1-2^{-b})(1-3^{-b})\,c_b .
\]
Before $\delta$ every even moment is therefore zero.
At each odd step a nonzero pair is opposite, with one common
square. The hypothesis on $[2](V+b)$ allows a scalar multiple
of the square, or a linear polynomial in the square at $b=1$.
If the pair reaches the even step $\delta$, its adjusted value is
\[
 \frac{6^\delta+3^\delta+2^\delta-1}{2\cdot6^\delta}\,\gamma_m\ne0.
\]
Together with the boundary value $\gamma_m$ this gives at most two
nonzero values. The hypothesis for $b=\delta$ allows the first two
powers, since $0\in V+\delta$ would imply $0\in[2](V+\delta)$.
\end{proof}

For $p=157$, $q=128\,113$ one has $\delta=4$, the numerator is
$1\,392$ and the three sumsets are $\{18,66,126\}$, $\{22,70,130\}$
and $\{24,72,132\}$. This gives a second verification of the moment
condition in the two-character example.

For $-1\in\D$, the lift $-1$ gives $P_b(-1)=(1-2^{-b})c_b$ by
$1+t^h=(1-t^{2h})/(1-t^h)$. This residue survives until the last step,
where its adjusted value is $(2-2^{-\delta})\gamma_m$. For $p=59$ and
$q=1\,115\,573$ this gives $25$. If $2^{\delta+1}=1$ in $\F_p$,
test (a) cannot remove $-1$ at this prime.
\subsection{Examples and the order of the tests}
The following computations use $t$ equal to the first nonidentity
$k$th power of $2,3,\ldots$ in $\F_q$. Each row is a one-prime
certificate except for the last two rows, which form one ordered
certificate. The last column records the size of $\D$ followed by
the numbers of surviving interior residues after each moment.
\begin{center}
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrlrrrl@{}}
\toprule
$p$ & $q$ & $V$ & $|B_q|$ & $m$ & $\gamma_m$ & Residue counts\\
\midrule
$37$ & $223$ & $\{32\}$ & 17 &34&20& $2\to0$\\
$37$ & $2\,591$ & $\{32\}$ & 16&32&26& $0$\\
$37$ & $57\,203$ & $\{32\}$ & 16&32&20& $48\to0$\\
$59$ & $14\,869$ & $\{44\}$ & 27&54&20& $8\to0$\\
$59$ & $1\,115\,573$ & $\{44\}$ & 27&54&11& $333\to9\to3\to1\to0$\\
$101$ & $178\,973$ & $\{68\}$ & 47&96&92& $24\to6\to0$\\
$157$ & $128\,113$ & $\{62,110\}$ & 76&152&97& $2\to0$\\
\midrule
$157$ & $81\,013$ & $\{62\}$ & 76&154&118& $2\to0$\\
$157$ & $1\,340\,153$ & $\{110\}$ & 75&154&12& $54\to0$\\
\bottomrule
\end{tabular}
\end{center}

\lead{The two-moment test with a vanishing top coefficient}
For $p=101$, $q=178\,973$, we have $k=1\,772$, $t=169\,658$,
$I=\{68\}$, $\gamma_{68}=78$ and $\gamma_{98}=0$. The nonzero
squares of $M$ form $\{14,37,47\}$. The first three powers have
indices $38,76,14$ modulo $100$ and are all allowed. The six surviving
residues have second moments $32,75,95$, each twice. The next three
power indices are $70,40,10$ modulo $100$. Hence Theorem~\ref{c-th:two}
applies. Sweeney's Theorem~2 cannot use this $q$ because $\D\ne\varnothing$,
and the translate test at $m=p-3$ would require $\gamma_{98}\ne0$.
For $p=157$, $q=128\,113$ both irregular indices are active,
with logarithms $66,76$. The two first moments are $91,66$,
so their common square is $117\bmod157$. The sumset
$[2](I+1)=\{18,66,126\}$ avoids zero and $76\ge\Threshold(2)=3$.

\lead{A missing power}
For $p=37$, $q=57\,203$, the nonzero squares are
$1,4,11,12,26,27,30$. The sixth power is forbidden since
$6\cdot 2\cdot33=0$ in $\Z/36$. The first seven consecutive
powers cannot certify this row by the simple test in Theorem~\ref{c-th:two}.
However the following polynomial equals one at all seven values and
uses only permitted powers in Lemma~\ref{c-lem:trace},
\[
 21X+21X^2+10X^3+19X^4+32X^5+9X^7\quad\text{over }\F_{37}.
\]

\lead{A fourth moment}
For $p=59$, $q=1\,115\,573$, $m=54$ and $\delta=4$.
The first step uses $25$ distinct nonzero squares. The second step
encounters nonzero values $28,42,48$ and leaves $2,1/2,-1$.
Their third moments are respectively $38,21,0$. The last survivor
$-1$ has fourth moment $14$. The offset is $11$, hence the last
two values to separate from zero are $11$ and $25$.
For the four steps the starting characters are respectively
$2(44+1),46,47,48$ modulo $58$, of orders $29,29,58,29$.
Thus the first $25,3,2,2$ powers, respectively, suffice.

\lead{Why order can matter}
For $p=157$ the last two primes have
\[
\begin{array}{c|rr}
 q&\gamma_{62}&\gamma_{110}\\ \hline
 81\,013&136&0\\
 1\,340\,153&111&143
\end{array}
\]
The first prime removes character $62$. With $V=\{110\}$ the
first-moment square at the second prime has character $66\bmod156$
of order $26$. Its nine nonzero values
\[
 14,\ 30,\ 67,\ 90,\ 110,\ 127,\ 141,\ 143,\ 156
\]
are therefore handled by the first nine powers.

For comparison, with both characters still present at the second
prime an exponent $j$ is forbidden precisely when
$126j+48b\equiv0\bmod156$ for some $0\le b\le2j$.
Every odd $j$ is allowed. Among the even $j$ only $2$ and $4$
are allowed. Indeed for even $j\ge6$ the congruence fixes one
class of $b\bmod13$ and the interval contains all such classes.
The nine values contain the three opposite pairs
$\pm14,\pm30,\pm67$. If a polynomial in \eqref{c-eq:selector} worked,
its even part $uX^2+vX^4$ would equal $1$ at all three pairs.
The nonzero quadratic or lower degree polynomial $uY+vY^2-1$
would have three distinct roots. This proves failure of that
particular test with full support.

\section{Further bounds from short relations}\label{shortmore}
We record consequences of Section~\ref{short} that do not require
an estimate on the odd support. In this appendix ERH denotes the
zero hypothesis on the Hecke functions in the class group prime
bound used below.

\begin{theorem}\label{d-th:rank}
Assume ERH for the class group prime bound of \cite[Theorem~1.1]{W}.
If $p\ge10^{12}$ and
\[
 \boxed{\displaystyle r\le \frac{p^{1/4}}{3(\log p)^{3/2}},}
\]
then there are no nontrivial points over $K$. The same conclusion holds
for each pair of bounds in the following table, independently of the
displayed inequality.
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Upper bound for $r$ & 1&2&3&5&9&15\\
Lower bound for $p$ &$2\cdot10^{9}$&$6\cdot10^{10}$&$4\cdot10^{11}$&
$5\cdot10^{12}$&$7\cdot10^{13}$&$10^{15}$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

\subsection{Explicit constants}\label{d-sec:constants}
We use the following consequence of ERH. By \cite[Theorem~1.1]{W}
with trivial modulus and the whole class group, every nontrivial class
group character is nontrivial at a degree-one prime of norm at most
\begin{equation}\label{d-eq:q}
 Q_p=(2.71(p-2)\log p+4.13)^2<(2.71p\log p)^2.
\end{equation}
Here $|D_K|=p^{p-2}$. If these primes failed to generate modulo $p$,
a nontrivial character of the quotient would contradict this assertion.
We keep ERH visible to distinguish the analytic input from our proof.
For the reported independent checks of the Dedekind ERH and Hecke
statements see \cite{ERH}. Equivalently, for the class characters one
can use the factorization of the Dedekind zeta function of the Hilbert
class field and holomorphy of nontrivial Hecke $L$-functions in the
open strip. No formal verification of the deductions here is asserted.

\begin{proof}[Proof of Theorem~\ref{d-th:rank}]
If $r=0$, Lemma~\ref{d-lem:family} immediately gives descent and
Proposition~\ref{d-prop:first} applies in the range of the theorem.
Let $r\ge1$ and first assume the general bound. Write $L=\log p$,
$x=rL$ and take $N=\lceil x/4\rceil$. Since $p\ge10^{12}$ we have
$x>24$ and $N+1\le x/3$. Also $x\le p^{1/4}/(3\sqrt L)$,
so $p-N-1>0.99p$ and $(r+2)(r+3)<p-2$.
By the arithmetic-geometric mean inequality,
\[
 A_N(r,p)\le e^4((N+1)/2)^2<14(N+1)^2,\qquad
 J_N\le N(N+1).
\]
It follows that $12A_N<168(x/3)^2<0.99p$ and
\[
 54Q_p J_N A_N<
 \frac{54\cdot7.5\cdot14}{3^8}\,p^3
 <(0.99p)^3 .
\]
Apply Propositions~\ref{d-prop:small} and~\ref{d-prop:first}.

For the tabulated bounds take the following $N$. The last two columns
are the upper bounds for $A_N(R,P)$ and $J_N$ used at the endpoint.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$R$ & $P$ & $N$ & $\lceil A_N(R,P)\rceil$ & $J_N$\\
\midrule
1&$2\cdot10^9$&6&319&33\\
2&$6\cdot10^{10}$&14&1267&169\\
3&$4\cdot10^{11}$&22&3132&403\\
5&$5\cdot10^{12}$&36&11837&1062\\
9&$7\cdot10^{13}$&72&41079&4216\\
15&$10^{15}$&130&129561&13669\\
\bottomrule
\end{tabular}
\end{center}
The companion script verifies \eqref{d-eq:small} with
$Q=(2.71P\log P)^2$ and these rounded bounds by integer arithmetic.
For $p\ge P$ and $r\le R$ the two ratios of right to left sides
using $A_N(R,p)$ and $Q=(2.71p\log p)^2$ increase. Their logarithmic
derivatives multiplied by $p$ are bounded below by $1-R/N$ and
$1-R/N-2/\log p$ respectively, both positive. The first-case
inequality also holds at every endpoint.
\end{proof}

\subsection{A criterion using only the irregular indices}\label{d-sec:sym}
Let $I=\{i\in\{2,4,\ldots,p-3\}:p\mid\operatorname{num}(B_i)\}$
and $\iota=|I|$. One can avoid a bound on the full rank, even without
Vandiver. Write $J_N^+=\sum_{a=1}^N(2a+\varphi(a))$.

\begin{proposition}\label{d-prop:symmetric}
Suppose degree-one primes of norm at most $Q$ generate $\Cl(K)/p\Cl(K)$.
Case~II is impossible if some $N\ge1$ satisfies
\begin{equation}\label{d-eq:sym}
 24 A_N(\iota,p)<p-2N-1,\qquad
 108Q J_N^+ A_N(\iota,p)<(p-2N-1)^3.
\end{equation}
Case~I is impossible if $(\iota+2)(\iota+3)<p-2$.
\end{proposition}
\begin{proof}
The statement for Case~I follows from Proposition~\ref{d-prop:first}.
For Case~II the even support of $\U$ is contained in $I$ by
Section~\ref{prelim}.
The functionals
\[
 M_a=L_a+L_{-a}\quad\text{on }\U
\]
kill the odd part. On each even component of exponent $i$ their
restrictions equal $2a^iL_1$ by \eqref{d-eq:equiv}. Thus they span
a space of dimension at most $\iota$, even when an eigenspace has
dimension greater than one. Lemma~\ref{d-lem:lattice} with $M_a$
in place of $L_a$ supplies a relation $\sum c_a M_a=0$ with
$D=\sum a|c_a|\le A_N(\iota,p)$.

For $z\in\mathbf P^1(\F_q)$ put $F(z,Y)=(1-zY)/(1-Y)$ for $z$ finite
and $F(\infty,Y)=Y/(1-Y)$. For a fixed $b\in G$ write $w_{\pm a}$
for the reductions of $u$ at $\mathfrak q_{\pm ab}$. Use
\[
 R(X)=\prod_{a=1}^N
   \left(F(w_a,X^a)F(w_{-a},X^{-a})\right)^{c_a}.
\]
Then $\deg R\le 2D$. Exactly as in Section~\ref{short}, $R(X)^k$ is constant
on at least $p-1-2N$ elements of $\mu_p$. The zeros and poles away
from $0,\infty$ number at most $J_N^+$.

The extra issue is that the two factors could cancel at the first
nontrivial degree. Let $a$ be the least index with $c_a\ne0$ and
$(w_a,w_{-a})\ne(1,1)$, if it exists. Write $z=w_a$ and $z'=w_{-a}$.
Define
\[
 (g(z),h(z))=
 \begin{cases}(z,z^{-1}),& z\in\F_q^\times,\\
 (0,0),&z=0\ \text{or}\ \infty .
 \end{cases}
\]
After removing the leading monomial including its scalar at each end,
the first possible coefficients, at $X^a$ at zero and $X^{-a}$ at
infinity, are respectively
\[
 c_a(2-g(z)-h(z')),\qquad c_a(2-g(z')-h(z)).
\]
This follows by expanding $F$ at both ends, and includes the two
boundary reductions. These coefficients cannot both vanish. If one
argument is on the boundary the other would have $g=h=2$, impossible
in characteristic $q>3$. Otherwise the equations give
$zz'+1=2z'=2z$, hence $z=z'=1$.

Thus the existence of this index implies that $R$ is not a monomial
times a constant. Apply the gcd estimate of Section~\ref{short} with $2D$ and
$J_N^+$ in place of $D$ and $J_N$. The result contradicts
\eqref{d-eq:sym}. Varying $b$ therefore forces all reductions to be $1$.
The proof of Corollary~\ref{d-cor:descent} now applies.
\end{proof}

\begin{corollary}\label{d-cor:irr}
Under the ERH input of Section~\ref{d-sec:constants}, there are no nontrivial points if
$p\ge10^{12}$ and $\iota\le p^{1/4}/(4(\log p)^{3/2})$. The following
alternative bounds also suffice, with no restriction on $r$.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
Cap $I_0$ on $\iota$ & Lower bound $P$ on $p$ & $N$ &
$\lceil A_N(I_0,P)\rceil$ & $J_N^+$\\
\midrule
1&$10^{10}$&6&417&54\\
2&$3\cdot10^{11}$&15&1399&312\\
3&$2\cdot10^{12}$&22&3901&656\\
5&$2\cdot10^{13}$&40&11435&2130\\
9&$3\cdot10^{14}$&78&41739&8018\\
15&$4\cdot10^{15}$&136&138314&24266\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}
\begin{proof}
If $\iota=0$ take $N=1$ in \eqref{d-eq:sym} for $p\ge10^{12}$.
Otherwise repeat Section~\ref{d-sec:constants} with $x=\iota\log p$ and
$N=\lceil x/4\rceil$. Use $J_N^+\le3(N+1)^2/2$,
$p-2N-1>0.99p$, $24A_N<336(x/3)^2<0.99p$, and
\[
 108Q_p J_N^+ A_N<
 \frac{108\cdot7.5\cdot(3/2)\cdot14}{3^4\cdot4^4}\,p^3
 <(0.99p)^3.
\]
The first-case inequality is immediate. For the table, verify
\eqref{d-eq:sym} at the lower endpoints as in Section~\ref{d-sec:constants} and use the
same logarithmic derivative bounds, now with $I_0/N$.
\end{proof}

\subsection{A split prime with interior residue points}\label{d-sec:eg}
Take
\[
 p=16\,843,\quad q=1\,878\,432\,419=111\,526p+1,\quad
 t=152\,489\,065.
\]
The complete list of irregular indices consists of $i=p-3$.
For this $p$ we use the $p$-rank $r=1$ from the computation of
Hart, Harvey and Ong \cite[pp.~1--3]{HHO}. The example makes
no use of ERH. To make the detection step explicit, put
\[
 E=\prod_{a=1}^{p-1}
   \left(\frac{1-\zeta^a}{1-\zeta}\right)^{-a^2}.
\]
This is a global unit. Its class satisfies
$\sigma_b[E]=b^{-2}[E]$, by changing the index and using
$\sum_{a\ne0}a^2=0\bmod p$.
In fact $[E]=[C_{p-3}]$, so Lemma~\ref{irrunits} gives $[E]\in\U$.
Here $L_1$ is taken with respect to the root $t$ above.

\lead{A relation with two terms}
At the chosen prime the direct product calculation gives
\[
 L_1([E])=15\,325,\qquad t^{15\,325}\equiv1\,221\,285\,700\pmod q.
\]
Thus $[E]$ spans $\U$. The local functional is nonzero, so this prime
already generates the class group modulo $p$ by duality. Equation
\eqref{d-eq:equiv} gives $L_1-4L_2=0$ on $\U$. Here $N=2,D=9,J_2=5$ and
\[
 p-3>108,\qquad
 (p-3)^3=4\,775\,581\,504\,000>
 4\,564\,590\,775\,740=54(q-1)\cdot9\cdot5 .
\]
Apply Corollary~\ref{d-cor:descent} and Proposition~\ref{d-prop:first}.
The group $H=(\F_q^\times)^p$ has $|H\cap(1-H)|=36$.
Hence the empty-intersection condition fails at this prime.
This is a check for a known exponent, now also covered by
Theorem~\ref{d-th:range}.

\subsection{Wolstenholme primes with at most two irregular indices}\label{d-sec:wol}
A Wolstenholme prime is a prime $p\ge5$ such that $p-3\in I$.
This character allows a rational relation independent of $p$.

\begin{theorem}\label{d-th:wol}
Assume the ERH input of Section~\ref{d-sec:constants}. For every Wolstenholme prime $p$
with $\iota\le2$, the equation $x^p+y^p=z^p$ has no solution in
$\Q(\zeta_p)$ with $xyz\ne0$.
\end{theorem}
\begin{proof}
First suppose $p\ge P_0=10^{11}$. Case~I follows from
Proposition~\ref{d-prop:symmetric}. To treat Case~II set
\[
 T=\{2,3,4,5,6,8,10,12,15\},\qquad S_0=\{1\}\cup T .
\]
Take $x\in\Z^T$, put $c_a=x_a$ for $a\in T$ and impose
\[
 c_1=-\sum_{a\in T}x_a/a^2\in\Z,\qquad
 \sum_{a\in S_0}c_a a^i=0\bmod p\quad(i\in I\setminus\{p-3\}).
\]
Since $\operatorname{lcm}(T)=120$, the integrality condition has
index at most $120^2$. On this lattice the remaining constraint has
index at most $p$. For every split prime the $c_a$ give a relation
on $M_a$ as in Section~\ref{d-sec:sym}, since $a^{p-3}=a^{-2}$ in $\F_p$.

\lead{Cancellation at one}
Let $P_+$ and $P_-$ be the sums of the absolute values of the positive
and negative coordinates of $x$, respectively. Write $w_a=a+a^{-2}$
for real weights in the rest of this proof. Define the norm
\begin{align*}
 B(x)&=\sum_{a\in T}w_a|x_a|-\min(P_+,P_-)\\
     &=\sum_{a\in T}(w_a-\tfrac12)|x_a|
                      +\tfrac12\left|\sum_{a\in T}x_a\right|.
\end{align*}
In particular $B(x)\ge\sum_{a\in T}|x_a|\ge\max_{a\in S_0}|c_a|$.
In the paired rational function of Section~\ref{d-sec:sym} each pair can
be written over $(1-X^a)^2$ with numerator of degree at most $2a$,
including when either residue is $0$ or $\infty$. Before cancellation
both degrees are at most $2\sum_{a\in S_0}a|c_a|\le2\sum_{a\in T}w_a|x_a|$.
The numerator contains $(1-X)^{2P_-}$ and the denominator contains
$(1-X)^{2P_+}$. Thus $\deg R\le2B(x)$. Since $S_0$ is closed under
divisors, the number of zeros and poles off $\{0,\infty\}$ is at most
\[
 J=2\sum_{a\in S_0}a+\sum_{a\in S_0}\varphi(a)=132+32=164 .
\]

\lead{Volume}
The lattice contains a nonzero $x$ satisfying
\[
 B(x)\le H(p):=\frac{24}{25}\left(9!\cdot14400\,p
                                    \prod_{a\in T}w_a\right)^{1/9}.
\]
To see this, take $y$ uniform on the simplex $\sum y_a=1$, $y_a\ge0$,
and $\epsilon_a$ independent fair signs independent of $y$. Put
$v_a=1/w_a$ and $Z_a=\epsilon_a v_a y_a$. In each orthant use radial
coordinates $x=tZ$. Integrating $t^8\,dt$ up to $1/B(Z)$ shows that
the volume ratio of the unit ball of $B$ to that of $\sum w_a|x_a|$
is $\mathbb E[B(Z)^{-9}]$.

The marginal density of each $y_a$ is $8(1-y_a)^7$ on $[0,1]$.
Hence $\mathbb E y_a=1/9$ and $\mathbb E y_a^2=2/(9\cdot10)$.
Using the independent signs and Cauchy--Schwarz for $|\sum Z_a|$ gives
\[
 \mathbb E B(Z)
 \le1-\frac1{18}\left(\sum v_a-\sqrt{\frac{18}{10}\sum v_a^2}\right)
 <\frac{24}{25}.
\]
Indeed $\sum v_a>7/4$ and $\sum v_a^2<1/2$. By Jensen's inequality
the volume ratio exceeds $(25/24)^9$. The reference ball has volume
$2^9/(9!\prod w_a)$. The ball $B(x)\le H(p)$ therefore has volume
greater than $2^9\cdot14400p$, proving the claim by Minkowski's theorem.

\lead{The endpoint}
At $P_0=10^{11}$ the ninth root in $H(P_0)$ is less than $1232$, so
$H(P_0)<1183$. With $Q=(2.71p\log p)^2$ we have
\[
 24H(p)<p-31,\qquad 108Q\cdot164\cdot H(p)<(p-31)^3 .
\]
For $p=P_0$ both tests hold with $1183$ in place of $H(P_0)$, as
checked by the companion script. The ratios of the right sides to
the left sides increase thereafter by the derivative calculation of
Section~\ref{d-sec:constants} with exponent $1/9$.

For each split prime up to $Q$ the paired function has constant $k$th
power on at least $p-1-2|S_0|\ge p-31$ roots. A nontrivial pair on
the support would give a nonmonomial function by Section~\ref{d-sec:sym},
since $|c_a|\le H(p)<p$. The gcd estimate there with the bounds
$\deg R\le 2H(p)$ and $\chi\le164$ contradicts the displayed tests.
Now \eqref{d-eq:q} supplies generators and Corollary~\ref{d-cor:descent}'s
argument completes the descent.

\lead{The two smaller primes}
By Booker, Hathi, Mossinghoff and Trudgian \cite[Theorem~1.1]{BHMT}
the only Wolstenholme primes below $P_0$ are $16\,843$ and
$2\,124\,679$. Both lie in the interval of Theorem~\ref{d-th:range}.
For the second one, Appendix~\ref{moments} also gives a direct
three-coefficient certificate in Case~II.
\end{proof}

\section{Paired factors and height}\label{pair}
Let $P=(u:v:1)$ be a nontrivial Case~II point with $u$ normalized
as in Section~\ref{prelim}. This changes neither the height nor
the equation. Set $n=\vp(v)\ge p$, $m=p(n-1)+1$ and $M=(p-1)/2$.
We refine \eqref{basic} when the class group rank is small.
\begin{theorem}\label{p-th:pair}
For each integer $1\le t\le M$ such that $\binom Mt>p^r$, one also has
\begin{equation}\label{p-eq:pair}
 h(P)\ \ge\ \frac{p}{2t}\left[
 \left(2n-3+\frac{2(n-1)}{p-1}\right)\log p-\log2\right]-2\log2 .
\end{equation}
\end{theorem}
For fixed $r$ and sufficiently large $p$ one may take $t=r+1$.
In this appendix $A_j$ denotes the following paired factor.
For $j=1,\ldots,M$ define
\[
 \beta_j=\frac1{(1-\zeta^j)(1-\zeta^{-j})},\qquad
 y=\frac{(1-u)^2}{u},\qquad
 A_j=W_jW_{-j}=u(1+\beta_j y).
\]
Here $\vp(\beta_j)=-2$, $\vp(y)=2m$, so $\vp(\beta_j y)=2p(n-1)$.
In particular any ratio of two products of $t$ of the $A_j$ is $1$
modulo $\la^{2p(n-1)}$.

\begin{lemma}\label{p-lem:distinct}
If $S,T\subseteq\{1,\ldots,M\}$ are distinct and of equal size, then
$\prod_{j\in S} A_j\ne\prod_{j\in T} A_j$.
\end{lemma}
\begin{proof}
The linear coefficient of
$\prod_{S}(1+\beta_j Y)-\prod_{T}(1+\beta_j Y)$ is
$B=\sum_{S}\beta_j-\sum_T\beta_j$. At every embedding the positive
numbers $\beta_j$ are permuted and their sum is $(p^2-1)/24$.
Indeed, logarithmic differentiation of
$\Phi_p(X)=1+X+\cdots+X^{p-1}$ at $1$ gives
$\sum_{j=1}^{p-1}[(1-\zeta^j)^{-1}-(1-\zeta^j)^{-2}]=(p^2-1)/12$.
Choose an embedding sending a term in the symmetric difference to
$1/(4\sin^2(\pi/p))$. This term exceeds $p^2/(4\pi^2)>(p^2-1)/48$,
so it dominates the sum of all other terms. Thus $B\ne0$.

If the products agreed, substituting $Y=y\ne0$ and dividing by $y$
would give $\vp(B)\ge 2m-4$ since a coefficient of degree $k\ge2$
has order at least $-2k$. The number $B$ is integral away from $\la$.
By \eqref{d-eq:depth} it would be integral everywhere and satisfy
\[
 p^{2m-4}\le |N_{K/\Q}B|\le ((p^2-1)/24)^{p-1}< p^{2p-2},
\]
which is impossible since $m\ge p+1$.
\end{proof}

\begin{proof}[Proof of \eqref{p-eq:pair}]
The subgroup of $K^\times/K^{\times p}$ giving unramified Kummer
extensions has order $p^r$ by class field theory and Kummer duality.
Lemma~\ref{d-lem:family} puts $A_j/A_1=U_j U_{-j}/U_{-1}$ in this subgroup. If
$\binom Mt>p^r$, two distinct $t$-subsets have equal products of
these classes. Write $R=\prod_S A_j/\prod_T A_j=z^p$ in $K$.
Lemma~\ref{p-lem:distinct} gives $R\ne1$.

After multiplying $z$ by a $p$th root of unity as in \eqref{d-eq:depth},
$\vp(1-z)=\vp(1-R)-(p-1)\ge2p(n-1)-(p-1)$.
Hence $h(z)\ge(2p(n-1)/(p-1)-1)\log p-\log2$.
On the other hand
\[
 p h(z)=h(R)\le 2t\,h(u)+4t\log2.
\]
Indeed, clear the factors $1-\zeta^{\pm j}$ in the ratio. Each of
its homogeneous coordinates has $2t$ linear factors in $(u,1)$
and $2t$ constant factors, all with coefficients of absolute value
at most one before taking differences. The triangle inequality costs
a factor two per factor at infinity and none elsewhere.
Rearranging proves the assertion.
\end{proof}

\section{Large split primes and local obstructions}\label{largeq}
\subsection{Prescribing support}
We now seek orbits that deliberately miss components. The distinction
between a density statement for fixed $p$ and an estimate uniform in
$p$ is essential here.

\begin{proposition}\label{s-rankone}
For any fixed $p\ge7$, there is a set of $r$ rational primes
$q=kp+1$ with $p\nmid k$, $s_q=1$, $b_q\ge2$, whose orbits generate
$A$. No size or initial reduction condition is asserted. For
$p\ge10^8$ under Dedekind GRH, the primes used for component $i$ can
be taken to satisfy
\[
 q\le \bigl(16p^{\,1+r-r_i}\log p\bigr)^2 .
\]
\end{proposition}
\begin{proof}
Fix $i\in I_*$ and $0\ne B\in\U^{(i)}$. Put
$V=\bigoplus_{j\ne i}\U^{(j)}$ and $F=K(V^{1/p})$.
Then $F/K$ is unramified, $[F:K]=D=p^{r-r_i}$, and $F/\Q$ is Galois.
Require that $\fq$ split in $F$ and detect $B,\zeta,C_2,C_4$.
These four classes are independent modulo $V$. Indeed $\U$ consists
of local $p$th powers at $\la$ since the prime $(\la)$ is principal.
The other three classes have nonzero local logarithms of respective
characters $1,2,4$ by Section~\ref{unitsec}, using $B_2=1/6$ and $B_4=-1/30$.
Thus none of the four tests becomes trivial over $F$.

Kummer theory and Chebotarev \cite{Ch} give relative density
$p^{-(r-r_i)}(1-1/p)^4$ among rational primes split in $K$.
Indeed over $K$ these are linear coordinate conditions on the
elementary abelian Galois group. The conditions are stable under
conjugacy over $\Q$. One may equivalently count prime ideals of $K$
since those of higher degree have density zero. The orbit has rank
one and detects the chosen $B$. Until the directions on component $i$
span its dual, take $B$ annihilated by all directions already selected
there. This takes $r_i$ steps per component.

For the bound, use Lemma~\ref{s-mass} over $F$ with $Z=(16Dp\log p)^2$.
Degree-one primes of $F$ lie above primes split in $F/K$.
Discarding splitting in each of the four degree-$p$ extensions leaves
weight at least
\[
 \tfrac12-1.1/16-4\bigl(1/(2p)+1.2/16\bigr)>0 .
\]
The residue fields are unchanged on restriction to $K$, so all four
nonvanishing tests descend.
\end{proof}

\lead{Exact distribution}
Among split rational primes with $p\nmid k$ the generating polynomial
of the relative densities for $s_q$ is
\[
 \prod_{i\in I_*}\left(p^{-r_i}+(1-p^{-r_i})T\right).
\]
This follows from independent uniform restrictions to the $r_i$-dimensional
components. Conditioning on $\zeta$ does not change the distribution.
For the test $b_q>s_q^2$, put $M=\lfloor\sqrt{h-1}\rfloor$.
Thus if $S>M$, the relative density passing the rank test is at most
$\binom{S}{M}p^{-(S-M)}$, by covering all allowed supports by
$M$-element sets. Already with $r-r_i=1$, the size estimate above is
$256p^4\log^2 p$, beyond $Y$. This does not bound the least such
prime from below.

\subsection{Why large split primes do not solve the moment problem}
The following restriction is independent of the height argument.
For a prime $q=kp+1$, choose $t$ of order $p$ in $\F_q^\times$.
Write $t^{\ell(b)}=b^k$ for $b\ne0$, and put
\[
 X(w)=(\ell(1-wt^h))_{h\in\F_p},\qquad
 w\in\F_q^\times\setminus\mu_p .
\]
\begin{proposition}\label{p-prop:surj}
For any surjective $\F_p$-linear map $L:\F_p^p\to\F_p^d$, $d\ge1$,
each value of $LX(w)$ occurs if $q>p^{2d+2}$.
\end{proposition}
\begin{proof}
For a fixed target let $N$ count its preimages. Expand by character
orthogonality. The trivial character contributes $q-p-1$ to $p^dN$.
Each nontrivial character gives a phase times a sum of an order-$p$
multiplicative character applied to
$\prod_h(1-wt^h)^{a_h}$, where the $0\le a_h<p$ are not all zero
because the transpose of $L$ is injective. If $m$ exponents are nonzero,
the polynomial has $m$ distinct roots and is not a $p$th power up to
scaling. By the Weil bound \cite[Theorem~5.41]{LN}, the complete sum
has absolute value at most $(m-1)\sqrt q$. Removing $0$ and the
remaining $p-m$ excluded arguments gives at most $(p-1)\sqrt q+1$.
Hence
\[
 p^dN\ge q-p-1-(p^d-1)((p-1)\sqrt q+1)>0
 \qquad(\sqrt q>p^{d+1}).
\]
\end{proof}

Write $\mu_j(w)=\sum_h h^j X(w)_h$, taking the weight $1$ for $j=0$.
The first three weights are independent, and $\mu_0=\ell(1-w^p)$.
Thus for every $q>p^8$ there is an interior point with
\[
 \mu_0=0,\qquad \mu_1=0,\qquad \mu_2=-\gamma_{p-3},\qquad
 \gamma_{p-3}=-\sum_{h\ne0}h^2\ell(1-t^h).
\]
Here $w^p$ and $1-w^p$ are nonzero $p$th powers. Both positive
moments are independent of the lift here, by translating $h$ and using
the vanishing lower moments. This point survives
the two tests on interior residues in Theorem~\ref{c-th:two},
including the shift in the second moment.
Consequently the two-moment test eliminating \emph{every} interior
residue can only succeed at $q\le p^8$. Existence at a positive density
of split primes for the separate character test cannot supply this step.
The bound says nothing against using other information about a solution.

\subsection{Why the initial reduction matters at large primes}
We give a local construction explaining why one cannot freely drop
the size restriction from the rank-one argument. Write
$C:u^p+v^p=1$ for the smooth projective Fermat curve in affine notation.
At an interior point consider the three families of functions
\[
 \frac{1-v\zeta^j}{1-v},\qquad
 \frac{u+v\zeta^j}{u+v}\quad(j\in\F_p),\qquad
 U_j=\frac{1-u\zeta^j}{1-\zeta^j}\frac{1-\zeta}{1-u\zeta}
 \quad(j\in G).
\]
The first two families arise from $v$ and $-v/u$. The third is the one used
at descent. Interior means the three projective coordinates are nonzero.

\begin{proposition}\label{s-cover}
Let $p\ge5$ and $L_0=p^{3(p-2)}$. For every prime $q\equiv1\bmod p$ with
$q>(2+p^2L_0)^2$ there exists an interior point over $\F_q$ at which
all the displayed functions are nonzero $p$th powers for every choice
of primitive root $\zeta\in\F_q$. This point lifts to $\Q_q$ with
the same properties.
\end{proposition}
\begin{proof}
Choose one root. Each displayed function has divisor divisible by $p$
on $C$. Indeed each linear form in a numerator or denominator defines
a line intersecting $C$ at a single coordinate-zero point with
multiplicity $p$, by direct substitution. All functions take value
one at the rational point $P=(1,0)$.

Adjoin simultaneous $p$th roots in the function field and take the
smooth complete cover through a lift of $P$ with all roots one.
More explicitly, over the open set where the functions are units take
the connected component of the finite \'etale root cover containing
that rational point, then normalize $C$ in its field. The component
is geometrically connected since it is smooth, connected and has a
rational point. At any missing point divide out the $p$th power of a
local parameter to reduce to adjoining roots of units. This proves
that the completed cover is everywhere unramified.

Each of the first two families contains $1$ and its product is a
$p$th power, respectively $(u/(1-v))^p$ and $(1/(u+v))^p$.
The third contains $U_1=1$. Thus the degree $d$ is at most $L_0$.
Since $2g_C-2=p(p-3)$, Riemann--Hurwitz and Hasse--Weil
\cite{RH,HW} give at least
\[
 q+1-\bigl(2+dp(p-3)\bigr)\sqrt q-3pd
\]
rational points above the interior. This is positive by hypothesis.
Changing $\zeta$ permutes the first two families and replaces the third
by ratios of its members. The point lifts by Hensel's lemma because
$p u^{p-1}\ne0$ in the residue field. All unit power conditions lift
as well.
\end{proof}

The same local point works over every prime above $q$. The logarithms
of all three families vanish there, compatible with the zero assignment
to their global classes. But $v$ is a unit, so the boundary conclusion
fails for these local data. This also applies to the arbitrarily large
rank-one primes of Proposition~\ref{s-rankone}. It supplies no global
Fermat point and makes no assertion about the bounded range.

\lead{A finite example}
At $p=5$ take $q=50\,111$ and $(u,v,t)=(33\,249,44\,815,31\,283)$.
Here $u^5+v^5=1$ in $\F_q$, $t$ has order five, $5\nmid k$ and
$\gamma_2=2$ in base $t$. All three families have zero logarithms.
The checker verifies every choice of root both modulo $q$ and on a
lift modulo $q^2$. This example concerns the local implication alone.

\subsection{Two small windows}
For $p=673$, the irregular indices are $408,502$. Using the Vandiver
and rank computation in \cite{HHO}, $\dim\U=2$ and $S^-=0$.
For each irregular index, $[C_i]\in\U$ by Lemma~\ref{irrunits}.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$q$ & $t$ & $\gamma_{408}$ & $\gamma_{502}$ & $\gamma_2$ & $\gamma_4$ & $b_q$ & $s_q$\\
\midrule
$64\,609$ & $39\,820$ & 211 & 0 & 600 & 238 &333&1\\
$103\,643$ & $21\,337$ & 0 & 406 & 357 & 104 &334&1\\
\bottomrule
\end{tabular}
\end{center}
The diagonal entries show that the two classes form a basis and that
the two orbits generate. Both primes are below
$\lfloor673^3/225\rfloor=1\,354\,760$. Directly $p-2>24$ and
$(p-2)^3>216(q-1)$, so Proposition~\ref{s-odd} with $c_1=1$ applies.
The algebraic proof of joint descent therefore works without an
analytic estimate for this example.

At $p=157$ there are exactly nine candidate primes under
$\lfloor157^3/225\rfloor=17\,199$. Both irregular components are
detected at every one, with $74\le b_q\le77$. The same argument
applies with $s_q=2$, and no rank-one choice exists in this window.
Neither small example is in the large-$p$ hypothesis of
Theorem~\ref{s-main}.

\section{Certificates and reproducibility}\label{cert}
\subsection{An independent check up to $100\,000$}
The smaller computation in this appendix uses older criteria and
does not assume the large-scale class group tables. For regular
primes the descent of Section~\ref{prelim} and the small-prime
argument of Section~\ref{d-sec:range} apply. For irregular primes
we use the following checks. We write $I_p=I$ to indicate the prime.
For each irregular $p\le\cutoff$ we find $r=2$ or $3$ with $r^{p-1}\not\equiv1\pmod{p^2}$. This excludes Case~I by \cite[Theorem~4]{K99}. Only $p=3511$ needs $r=3$, and $3^{3510}\equiv24578\pmod{3511^2}$.

\subhead{The auxiliary prime}
We use the following specialization of \cite[Theorems 7 and 9]{K95}. Our $p,q$ are Kolyvagin's $\ell,p$, respectively. Choose a prime $q=kp+1$ with $p\nmid k$. Write $H=(\F_q^\times)^p$ and require
\begin{equation}\label{a-eq:subgroup}
 H\cap(1-H)=\varnothing .
\end{equation}
Dividing by the last coordinate shows that \eqref{a-eq:subgroup} is equivalent to the absence of nontrivial points of $F_p$ over $\F_q$. For an element $t\in\F_q^\times$ of order $p$, define $\nu(u)\in\F_p$ by $t^{\nu(u)}=u^k$ for $u\in\F_q^\times$. For even $2\le i\le p-3$ put
\begin{equation}\label{a-eq:prod}
 \gamma_i=-\sum_{a=1}^{p-1}a^{-i}\nu(1-t^a),\qquad
 R_i=t^{\gamma_i}=
 \left(\prod_{a=1}^{p-1}(1-t^a)^{[-a^{p-1-i}]_p}\right)^k ,
\end{equation}
where $[\,\cdot\,]_p$ denotes the least nonnegative residue modulo $p$. Indeed, for $\sigma_a(\zeta_p)=\zeta_p^a$, the idempotent for the character $a\mapsto a^i$ in $\F_p[\mathrm{Gal}(\K/\Q)]$ is $-\sum_a a^{-i}\sigma_a$. Evaluating the corresponding component of $1-\zeta_p$ at $\zeta_p\mapsto t$ and taking its $k$th power gives \eqref{a-eq:prod}. Thus the nonvanishing test is $R_i\ne1$.

\begin{criterion}[Kolyvagin]\label{a-crit}
Let $p$ be irregular. Suppose \eqref{a-eq:subgroup} holds and $R_i\ne1$ for every $i\in I_p\cup\{p-3\}$, all at the same auxiliary prime $q$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $I_p=\{i\}$, require also $R_{p-5}\ne1$ when $i=p-3$. Then both cases are excluded.
\item If $i\not\equiv2+j+l\pmod{p-1}$ for all $i,j,l\in I_p$, with repetitions allowed, then Case~II is excluded.
\end{enumerate}
\end{criterion}
\noindent In the notation of \cite{K95}, $q\in J_2$ follows from \eqref{a-eq:subgroup}, $p\nmid k$ and $R_{p-3}\ne1$. The remaining tests for $i\in I_p$ give $D(\{q\})=\varnothing$. Indeed, $D(\{q\})$ consists of the $p-i$ with $i\in I_p$ and $R_i=1$. Parts~(i) and~(ii) now follow from Theorems~9 and~7, respectively.

We enumerated the $9\,591$ odd primes up to $\cutoff$ by trial division. To obtain the complete set $I_p$ for each $p$, we divided the two truncated series in $T^2$ over $\F_p$ using
\[
 \frac{\cosh T}{\sinh T/T}=T\coth T
     =\sum_{j\ge0}\frac{2^{2j}B_{2j}}{(2j)!}T^{2j}.
\]
Through degree $p-3$ the denominator series has constant term one and all factorials used are invertible modulo $p$. Its quotient therefore detects every irregular index by a zero coefficient at positive degree.

For each irregular $p$ the Case~I test succeeded. We tried even $k\le 2\,000$ in increasing order, omitting multiples of $p$ and $6$. If $6\mid k$, a primitive sixth root $v$ belongs to $H$ and $1-v=v^{-1}\in H$, so \eqref{a-eq:subgroup} fails. For each prime $q=kp+1$ satisfying \eqref{a-eq:subgroup}, we used the first $t=s^k\ne1$ for $s=2,3,\ldots$ in $\F_q^\times$ to test \eqref{a-eq:prod}. The largest $k$ needed was $202$. The following counts include every prime in the range.
\begin{center}
\begin{tabular}{@{}lrrl@{}}\toprule
$|I_p|$ & Primes & Irregular pairs & Result applied\\ \midrule
$0$ & $5\,802$ & $0$ & Sections~\ref{prelim} and~\ref{d-sec:range}\\
$1$ & $2\,928$ & $2\,928$ & Criterion~\ref{a-crit}(i)\\
$\ge2$ & $861$ & $1\,867$ & Case~I test and Criterion~\ref{a-crit}(ii)\\ \midrule
Total & $9\,591$ & $4\,795$ & \\
\bottomrule\end{tabular}
\end{center}
Every prime with $|I_p|\ge 2$ passed the index condition in part~(ii). For each irregular prime, one $q$ sufficed for all the required products. Thus both cases are excluded throughout the range.

\subhead{Cross-checks}
The verification tables record $p,I_p,q,k,t$, the tested indices and their logarithms. The program pairs $a$ with $p-a$ using $\nu(1-t^{-a})=\nu(1-t^a)-ka$. A second program recomputed all $8\,584$ products directly, without logarithms, and checked each of the $4\,795$ listed pairs by the congruence
\[
 (c^i-1)B_i\equiv i c^{i-1}
 \sum_{a=1}^{p-1}\left\lfloor ca/p\right\rfloor a^{i-1}\pmod p
 \qquad(c^i\not\equiv1\pmod p,\ p\nmid c).
\]
This follows by summing $(ca-p\lfloor ca/p\rfloor)^i$ modulo $p^2$ and using $\sum_{a=1}^{p-1}a^i\equiv p B_i\pmod{p^2}$ for the indicated even indices. We also checked the entire index lists by a second method. Take a primitive root $g$ modulo $p$, $c=g$, $m=(p-1)/2$ and $a_j=[g^j]_p$. For $i=2r$, pairing $a_j$ with $p-a_j$ rewrites the sum as
\[
 \sum_{j=0}^{m-1}(2\lfloor ga_j/p\rfloor+1-g)a_j^{-1}g^{2jr}\pmod p.
\]
Since $g^{2jr}=g^{j^2}g^{r^2}g^{-(r-j)^2}$, one polynomial product evaluates all $1\le r<m$. The zero sets agreed for all $227\,183\,881$ indices tested.
The file \texttt{original/checks.csv} contains one row for each of
the $9\,591$ odd primes, including the $3\,789$ irregular primes.

\subsection{An extension to $125\,000$ and additional moment certificates}
The same criterion works on a second block. Each of its irregular
primes admits the required test with base $2$ or $3$ in Case~I.
In Case~II the singletons pass Criterion~\ref{a-crit}(i) and the
remaining rows pass Criterion~\ref{a-crit}(ii).
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Range & $|I|=0$ & $|I|=1$ & $|I|\ge2$ & Pairs & Products\\
\midrule
$3\le p\le100\,000$ & $5\,802$ & $2\,928$ & $861$ & $4\,795$ & $8\,584$\\
$100\,000<p\le125\,000$ & $1\,326$ & $631$ & $185$ & $1\,047$ & $1\,863$\\
\midrule
Total & $7\,128$ & $3\,559$ & $1\,046$ & $5\,842$ & $10\,447$\\
\bottomrule
\end{tabular}
\end{center}
The second block adds $120\,496\,661$ even indices checked by the
two algorithms, for a total of $347\,680\,542$. The file
\texttt{moments/frontier.csv} records the ordinary certificates.
The alternative certificates are in \texttt{moments/frontier\_sixth.csv}.
These two blocks provide a proof up to $125\,000$ independent of
the input on the least detecting prime in Section~\ref{d-sec:range}.

\lead{Using the least auxiliary prime}
For $328$ of the $816$ irregular primes in the second block, the least
prime $q\equiv1\bmod p$ has just the two primitive sixth roots in $\D$
and passes Theorem~\ref{c-th:main} with the translate test
\eqref{c-eq:shift} and nonzero first moment at both roots. Of these, $135$ have $q=6p+1$ and
$78$ have $|I|\ge2$. In every one of the $328$ rows the auxiliary prime
used in the ordinary certificate is larger.
The checker verifies $M$ at both roots by powering the weighted products
directly and checks $755$ additional character products. For example,
\[
\begin{gathered}
 p=100\,357,\qquad I=\{74\,592\},\qquad (q,k,t)=(602\,143,6,64),\\
 (\gamma_{74\,592},c)=(1\,457,84\,363),\qquad
 M(112\,774^p\bmod q)=87\,620 .
\end{gathered}
\]
The certificate with $\D=\varnothing$ uses $q=4\,014\,281$.

\subsection{Guide to the computations}
The paths below refer to the authors' verification files. The
Python programs and tables can be distributed separately under
\texttt{anc/}. The independent C\# programs are not included in this
deposit. No ancillary file is needed to compile the paper.
\begin{itemize}
\item For Section~\ref{d-sec:range}, run the range, unit and split-prime
tests in \texttt{short/} and the additional \texttt{combined\_check.py}
for the final fifteen rows. These checks do not reproduce the
external class group computations of \cite{BH,HHO}.
\item For the determinant bounds, use \texttt{quadratic/verify.py}.
The other two scripts there verify the example at $p=2\,124\,679$.
The ordered moment examples and tests of the normalized rows
in Theorem~\ref{c-actual} are in \texttt{ordered/}.
\item The calculations on local rows, analytic constants and prescribed
orbits are in \texttt{orbits/} and \texttt{select/}. See \texttt{short/}
also for Appendix~\ref{shortmore} and \texttt{heights/} for
Appendix~\ref{pair}.
\end{itemize}
\subhead{Attribution and responsibility}
Chung Pang Mok proposed this question for the present study. The human authors take full responsibility for the entire work, including the arguments, code and text prepared with OpenAI Codex.

\end{document}